\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The growth exponent of the quadratic Waring function and extremal Pythagoras numbers of totally real orders},
  pdfauthor={Shiwei Chen},pdfsubject={Number theory}}
\newtheorem{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathcal N}
\newcommand{\LL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\tp}{^{\mathsf T}}
\DeclareMathOperator{\Gram}{Gram}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\begin{document}

\title[Quadratic Waring and extremal Pythagoras numbers]
  {The growth exponent of the quadratic Waring function and extremal Pythagoras numbers of totally real orders}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 20, 2026}

\begin{abstract}
Let \(g_{\Z}(d)\) be the greatest minimal length of a sum of squares
of integral linear forms in \(d\) variables. For integral bilinear
forms in groups of \(r\) and \(e\) variables we prove that the
corresponding number is exactly \(g_{\Z}(re)\). A unimodular shear
forces uniqueness of the integral positive semidefinite Gram on
restriction to products. For any fixed \(r\), the same number is
the maximum over totally real orders of degree \(e\) in \(r\) free
variables. In each degree \(e\ge2\) infinitely many cyclic fields
attain it in their maximal orders.

We prove \(11\le g_{\Z}(7)\le14\) and \(13\le g_{\Z}(8)\le32\).
The first upper bound combines a finite search with descent at
three. The second uses binary projections alone. In general,
\[
 \frac{d^2}{12845056(\log_2 d)^2}<g_{\Z}(d)
       \le 4096d^2\ceil{\log_2(2d)}
\]
for \(d\ge4^{1024}\), with the upper bound valid for every \(d\ge1\).
Lean 4.34.1 checks these two growth estimates and the resulting
exponent two. We determine the limits of counting at fixed trace
and of embedding by projected dual minima. Quadratic order of
growth remains open.

We also obtain primitive embeddings in \(\Z^{20d}\) at squared
minimum \(Cd^{3+2/15}\) and at multiplier \(Cd^{2+2/15}\).
For fixed \(d\ge2\) and even \(m\ge4\), the greatest length of a sum
of integral linear \(m\)-th powers at height at most \(H\) has order
\(\log(2H)\).
\end{abstract}
\maketitle

\section{Introduction}

How many squares of integral linear forms are needed to write a
quadratic form known to be a sum of such squares? Equivalently, given an
integral matrix \(A\) with \(d\) columns and arbitrarily many rows,
how few rows can an integral matrix \(B\) have if
\[
                         B\tp B=A\tp A?
\]
Let \(g_{\Z}(d)\) be the least number of rows that suffices for every
such \(A\) with \(d\) columns. Throughout, Gram matrices are integral as
\emph{bilinear} forms, singular forms are allowed, and zero is the empty
sum. Write
\[
       L_d=\ceil{\log_2(2d)},\qquad W(d)=4096d^2L_d\quad(d\ge1),
       \qquad W(0)=0.
\]

\begin{mainthm}[Growth exponent]\label{thm:waring}
For all \(d\ge1\) one has \(g_{\Z}(d)\le W(d)\). In fact
\(W(\rank A)\) rows suffice for \(A\tp A\). Moreover
\begin{equation}\label{eq:growth}
 g_{\Z}(d)>\frac{d^2}{12845056(\log_2 d)^2}
                   \qquad(d\ge4^{1024}).
\end{equation}
The lower bound holds even for positive definite Grams admitting
a factor with entries in \(\{0,1\}\) containing an identity block. Consequently
\[
             \lim_{d\to\infty}\frac{\log g_{\Z}(d)}{\log d}=2 .
\]
\end{mainthm}

This rules out the linear growth suggested in the 2015 MathOverflow
question of Hans \cite{MO}. The bound there must work independently
of the initial number of rows. The ratio between our upper and lower
bounds is \(O((\log d)^3)\). Closing this gap remains open here.
In particular these estimates leave \(g_{\Z}(d)=\Theta(d^2)\)
undecided. Theorem~\ref{thm:ceilings} identifies two limits of
the methods used to prove the bounds. Even counting competitors
up to row signs and permutations at a given trace cannot improve
the order of the lower estimate. On the upper side, an embedding
criterion based on projected dual minima alone requires a logarithmic
factor if it is to apply to arbitrary integral lattices.

The restriction to forms already representable by squares is essential.
The classical question associated with Mordell \cite{Mordell} asks
whether every positive definite integral form in \(d\) variables is
a sum of \(d+3\) squares of integral linear forms. This holds for
\(d\le5\) \cite{Ko37}. Schinzel \cite{Schinzel} completed Mordell's
original argument for binary forms and recorded Ko's independent proof.
In rank six the lattice \(E_6\) has no such representation of any
length \cite{CS,KO96,KO97,Ko39}. On the representable class,
\(g_{\Z}(d)=d+3\) for \(1\le d\le5\) and \(g_{\Z}(6)=10\)
\cite{KO97,BCIL}. Allowing singular Grams does not change this
invariant. Pass to a basis of the integral column lattice and pad
its Gram by an orthogonal identity to reach dimension \(d\).
A factor of the padded Gram restricts to the basis and pulls back
along the integral coordinates of the original columns.

Kim and Oh obtained the lower bound \(\floor{(3d+2)/2}\)
\cite[Corollary 4]{KO96} and further estimates \cite{KO02,KO05},
including \cite[Corollary 4.2 and Theorem 4.3]{KO05}
\[
  2d-\ceil{\log_2 d}-2\le g_{\Z}(d)
          \ll 3^{d/2}d\log(2d).
\]
Their lower-bound construction uses separating sets.
Beli, Chan, Icaza and Liu \cite[Theorem 1.1]{BCIL} obtained the upper
bound \(\exp(O(\sqrt d))\). They combine a large-minimum theorem
with recursion on a short direction
\cite[Propositions 5.3--5.4]{BCIL} and also use descent to a
coordinate image in their finiteness proof for Hermitian lattices
over CM fields \cite[Appendix~A, pp.~18--19 of v1]{BCIL}.
For the polynomial upper bound, proved in the earlier version
\cite{Chen}, a failed inequality for a projected dual basis selects a
sublattice of rank \(\ell\). We retain fewer than \(4096\ell dL_d\)
whole rows and the remaining image loses at least \(\ell\) dimensions.
If no inequality fails, we build an embedding directly.

The lower bound uses the positive off-diagonal support of the Gram
only to distinguish inputs. A competing factor can have arbitrary
signs and cancellations. Its trace budget still bounds its entrywise
absolute sum. Section~\ref{sec:lower} combines these two observations
and explains the relation to earlier hypergraph recovery theorems.
Appendix~\ref{sec:packing} gives an independent construction using
sublattices. It works even against factors over any totally real
order of bounded degree, with uniform constants.

\subsection{Extremal orders}
For an order \(R\) in a totally real number field, let \(g_R(r)\) be
the greatest minimal length among sums of squares of \(R\)-linear
forms in \(r\) free variables. Its value at \(r=1\) is the
Pythagoras number \(P(R)\), the least number of squares needed for
every sum of squares in \(R\). For \(r,e\ge1\) define \(B(r,e)\)
as the greatest minimal length among polynomials
\[
       P(X,Y)=\sum_\nu (X\tp C_\nu Y)^2,\qquad
       C_\nu\in\Z^{r\times e}.
\]
Length here is taken over all decompositions of the \emph{polynomial}
into squares of integral bilinear forms. For an order of degree \(e\),
\begin{equation}\label{eq:bridge}
 g_R(r)\le B(r,e)\le g_{\Z}(re),\qquad B(1,e)=g_{\Z}(e).
\end{equation}
Indeed, one may first compress a Gram on \(re\) formal coordinates
and then substitute the products \(X_iY_j\). For the first inequality
expand each coefficient of an \(R\)-linear presentation in an integral
basis \(\beta\), compress the resulting bilinear polynomial, and
evaluate at \(Y=\beta\). With one \(X\)-variable one simply removes
its square. The bounds imply that the integer maxima exist.

Two kinds of relations could reduce length. Product coordinates
already satisfy the equations of the Segre variety. Evaluation
at \(\beta\) introduces further quadratic relations.
Section~\ref{sec:extreme} treats the first loss by changing the
integral basis of a Gram before restriction. For the second, we
bound the coefficients of every competing decomposition uniformly
and vary the basis of the order to exclude each of the resulting
finitely many relations.

\begin{mainthm}[Integral bilinear length and extremal orders]\label{thm:extreme}
For all \(r,e\ge1\),
\begin{equation}\label{eq:bilinear}
       \max_{[K:\Q]=e}g_{\OO_K}(r)=B(r,e)=g_{\Z}(re),
\end{equation}
where \(K\) ranges over totally real fields. In fact every integral
positive semidefinite Gram of size \(re\) admits a unimodular
congruence after which it is the unique integral positive semidefinite
Gram of its restriction to \(X\otimes Y\).

For every \(e\ge2\) there is a sequence of cyclic totally real fields
\(K\) of degree \(e\) with pairwise coprime squarefree conductors such
that, for every fixed \(r\ge1\), eventually
\[
               g_{\OO_K}(r)=B(r,e)=g_{\Z}(re).
\]
The same conclusion holds for \(g_{\Z+m\OO_K}(r)\) as \(m\to\infty\)
in any fixed totally real field \(K\) of degree \(e\). Both statements
hold simultaneously for any prescribed finite list of arities.

In particular, writing the maximum over totally real fields, we have
\begin{equation}\label{eq:max}
 P_{\max}(e):=\max_{[K:\Q]=e} P(\OO_K)=g_{\Z}(e),\qquad
 \lim_{e\to\infty}\frac{\log P_{\max}(e)}{\log e}=2.
\end{equation}
In every arity the maximum of \(g_R(r)\) is \(g_{\Z}(re)\), whether
one ranges over all totally real orders of degree \(e\) or only over
rings of integers of cyclic totally real fields. For \(e\ge2\),
infinitely many such fields attain \(P_{\max}(e)\), with
\(P_{\max}(5)=8\) and \(P_{\max}(6)=10\).
\end{mainthm}

The theorem attains the degree bound implicit in the proof of
Kala and Yatsyna \cite[Proposition 3.1 and Corollary 3.3]{KY18}
and explicit in Kr\'asensk\'y and Yatsyna
\cite[Theorems 1.1--1.2]{KrY}. The invariant \(g_R(r)\) concerns free variables.
The lattice invariant \(G_R(r)\) also allows nonfree projective
modules over maximal orders
\cite[Theorem 1.4]{KrY}. Already \cite[Proposition 5.3]{KrY}
gives \(g_{\OO_K}(2)\ge7\) for \(K=\Q(\sqrt n)\), \(n\ge17\)
squarefree and \(n\equiv1\bmod4\). Thus \eqref{eq:bridge} and
\(g_{\Z}(4)=7\) give \(B(2,2)=7\). The general bilinear
equality answers the question left after Theorem~2 in the preceding
version \cite{ChenTwo}. For example \(B(2,3)=B(3,2)=10\).
Blekherman, Dunbar and Zhou \cite{BDZ} study real sums of squares
on the Segre variety. Our proof recovers a skew pairing from a
congruence that uses the discreteness of integral Gram entries.

Several low-degree equalities were known. The quadratic
classification of Peters and earlier authors, collected in
\cite[Theorem 3.1]{KRS}, gives \(P=5\) outside six real quadratic
orders. Tinkov\'a \cite[Theorem 1.1]{TC} proved \(P=6\) for the
simplest cubic orders with parameter at least three, including
infinitely many cyclic maximal orders. For biquadratic fields there
are families with lower bound six
\cite[Theorem 1.1]{TB}, \cite[Theorem 2.1]{Dom}, and infinite
families with \(P=7\) by Kr\'asensk\'y, Ra\v{s}ka and Sgallov\'a
\cite[Theorems 1.1 and 5.3]{KRS} and Tinkov\'a
\cite[Theorem 1.2]{TB}. The biquadratic Galois group is
\(C_2\times C_2\). Theorem~\ref{thm:extreme} gives cyclic
examples also in degree four.

Equality need not hold field by field. Kr\'asensk\'y \cite{KrC}
proved \(P(\OO_{\Q(\zeta_7)^+})=4\). Sasaki's theorem
\cite[Theorem 7.7]{KRS} gives \(g_{\OO_{\Q(\sqrt5)}}(2)=5\),
and He and Hu \cite{HH} give \(P\le5\) for quartic orders containing
\(\sqrt2\). Such a suborder need not persist in \(\Z+m\OO_K\).
Scharlau \cite{Sch} proved unboundedness as the degree varies.
For infinite extensions and the question of bounds across all fields
see Daans, Gajovi\'c, Man and Yatsyna \cite{DGMY}.
Equation~\eqref{eq:max} describes the maximum in each degree.
It gives no growing lower bound along every sequence of fields.

Universal rank is a separate problem, requiring representation of
every totally positive integer. In their December 2026 revision,
Kala, Kominers, Oller and Yatsyna \cite[Theorem 1.2]{KKOY}
settled Kitaoka's conjecture by showing that the totally real fields
admitting a classical universal ternary form are exactly
\(\Q(\sqrt2),\Q(\sqrt3),\Q(\sqrt5)\).
We make no claim on universal rank.

\subsection{Seven and eight variables}
Kim and Oh \cite[Theorems 4.1 and 4.2]{KO02} obtained the intervals
\([11,24]\) and \([13,37]\) in 2002. Theorem~\ref{thm:small}
improves the upper endpoints to \(14\) and \(32\), respectively.
In seven variables the key is a set of four positions that stays
fixed under changes of representation. In eight variables we use
the restrictions imposed simultaneously by all binary projections
along a line. These arguments are independent of the bilinear
equality. By \eqref{eq:bilinear} each interval also bounds the
degree maximum in any arity with the corresponding product \(re\).

\subsection{Scope of verification}
The Lean 4.34.1 development extends \cite{Chen} to check both bounds
in Theorem~\ref{thm:waring} and the limit. It includes the positive
definite examples with a binary factor containing an identity block.
It also checks the Conway--Sloane bound \eqref{eq:phi} and the original
embedding theorem, including \(20d\) coordinates at quartic squared
minimum. Theorems~\ref{thm:extreme}, \ref{thm:small}
and~\ref{thm:ceilings}, the sharper \(20d\) thresholds and the
obstructions lie outside this formalization. The companion program
\texttt{verify\_certificates.py} checks finite instances by exact
arithmetic. It also runs the exhaustive searches used in rank seven,
including the C++17 program \texttt{ternary\_certificate.cpp}.
The formal verification section lists the checked statements.

\subsection{The primitive embedding criterion}
A lattice is positive definite in its real span. We write
\(\det\Lambda\) for its Gram determinant, \(\mu(\Lambda)\) for its
least nonzero squared length, \(\Lambda^*\) for its Euclidean dual,
and \(I_H\) for the standard lattice \(\Z^H\). An isometric embedding
is primitive if its cokernel is torsion-free. Choose a basis
\(y_1,\ldots,y_d\) of \(\Lambda^*\) by taking at each step a shortest
nonzero vector after orthogonal projection off the preceding span,
and lifting it to the dual lattice. Denote the orthogonalized vectors
by \(\wh y_j\) and put
\[
          z_j=\norm{\wh y_j}^2,\qquad q_j=\max_{i\le j}z_i.
\]
The second line of the following table uses a positive
integer \(t\) and \(B_0=\ceil{(4Md)^{1/(2t)}}\).
\begin{equation}\label{eq:table}
\begin{array}{l|ccc}
 &M&T&H\\ \hline
 \text{small threshold}&4096dL_d&M&64dL_d\\
 \text{linear dimension}&4096td&MB_0^2&5(t+2)d
\end{array}
\end{equation}
A third choice, for an integer \(t\ge2\), uses a shorter pivot.
With \(B_1=\max(4,\ceil{(4Md)^{1/(2t)}})\), take
\begin{equation}\label{eq:short}
       H=(t+5)d,\qquad M=2^{20}H,\qquad T=MB_1^2 .
\end{equation}
An integral lattice is \(s\)-integrable if its dilation by \(\sqrt s\)
embeds in some \(I_h\). For positive integers \(s\), let \(\phi(s)\)
be the first rank of an integral lattice failing this condition,
with value \(+\infty\) if there is none.

\begin{mainthm}[Primitive embedding and scaling]\label{thm:embed}
Let \(d\ge1\) and choose \(M,T,H\) by \eqref{eq:table} or \eqref{eq:short}.
\begin{enumerate}
\item If an integral lattice \(\Lambda\) of rank \(d\) admits a basis
of the dual as above with \(q_d\le1/T\), it embeds primitively in
\(I_H\). The embedding matrix in any lattice basis can be chosen with
a \(d\)-row minor of determinant \(\pm1\).
\item The dual condition holds if \(\mu(\Lambda)\ge d^2T\).
\item For every positive semidefinite integral matrix \(G\) of any
size and rank \(d\), and every integer \(s\ge dT\), there is an
integral matrix \(B\) with at most \(H\) rows and \(B\tp B=sG\).
Its column lattice can be taken primitive in the ambient standard
lattice.
\end{enumerate}
In particular
\begin{equation}\label{eq:phi}
              \phi(s)>\frac1{64}\sqrt{\frac{s}{L_s}}
                      \qquad(s\in\Z_{\ge1}).
\end{equation}
\end{mainthm}

The first line of \eqref{eq:table} gives the thresholds \(4096d^3L_d\)
for the minimum and \(4096d^2L_d\) for scaling. The second gives
\(O_t(d^{3+2/t})\) and \(O_t(d^{2+2/t})\). For \(t=2\) one has
\(B_0=\ceil{(32768d^2)^{1/4}}\le15\sqrt d\), so a quartic minimum
suffices for an embedding in \(20d\) coordinates.
For \eqref{eq:short}, \(B_1^2=O_t(d^{2/t})\). At \(t=15\)
the same \(20d\) coordinates therefore suffice at
\begin{equation}\label{eq:twenty}
         \mu(\Lambda)\ge C d^{3+2/15}
         \qquad\text{or, for scaling,}\qquad s\ge C d^{2+2/15}
\end{equation}
with an absolute constant \(C\). The original parameter choices
\eqref{eq:table} retain the rational algorithm of
Section~\ref{sec:bits}, with polynomial bit cost given the
projected basis and the four-square witnesses.
In the other direction, Proposition~\ref{prop:volume} gives
integral lattices of squared minimum \(\gg d^2\log d\) with no
representation in any \(I_H\). A uniform minimum threshold
\(C d^{2+\alpha}\) for \(20d\) coordinates requires
\(\alpha\ge1/38\), even without primitivity.

By the results of Ko and Mordell recalled above, \(\phi(1)=6\)
\cite{Ko37,Ko39,KO97}. Conway and Sloane \cite[Theorem 1]{CS} proved
\(\phi(2)=12\) and \(\phi(3)=14\), and gave the upper bounds \(4s+2\)
for odd \(s\) and \((2\pi\mathrm e+o(1))s\) for even \(s\). The lower
bound in \cite[Theorem 6.1]{BCIL} has order \((\log s)^2\). The
eutactic-star characterization of integrability \cite{CS,YY} underlies
the trace argument of Section~\ref{sec:trace}. The embedding of
Section~\ref{sec:construction} combines a variable radix with the upper
barrier of Batson, Spielman and Srivastava \cite{BSS}. The additional
constraint is integrality, since each row must be taken from a
prescribed translate and, unlike in spectral sparsification, cannot be
rescaled afterwards.

\subsection{Existence over orders and for repeated targets}
For part~(i) of Theorem~\ref{thm:lift}, let \(A\) be a totally real field, a CM field, or a totally definite
quaternion algebra over a totally real field. Use respectively the
identity, complex conjugation or canonical conjugation as involution.
Write \(A_{\R}=\prod_\nu D_\nu\), with one factor for each real place
of the fixed field. All \(D_\nu\) are of the same type \(\R,\C\)
or \(\HH\), of real dimension \(r=1,2\) or \(4\). Put
\[
  \tau(a)=\sum_\nu\Rea(a_\nu),\qquad B(a,b)=\tau(a^*b).
\]
For a conjugation-stable order \(R\) with integral basis \(b_1,\ldots,b_e\)
define
\[
   D=\det(2B(b_i,b_j))_{i,j=1}^e,\qquad
   \NN_R=\sum_{a\in R}\Z\,a^*a .
\]
For part~(ii), recall that the scale of an integral lattice is the
positive generator of the ideal of all its pairings. Write
\(L^{\perp k}\) for the orthogonal sum of \(k\) copies of \(L\).

\begin{mainthm}[Integral lifts]\label{thm:lift}
The following assertions hold for the choices in \eqref{eq:table}.

\smallskip
\noindent\textup{(i)}
Let \(X\) be a finitely generated projective right \(R\)-module
with \(X_{\Q}\simeq A^d\), \(d\ge1\). Suppose \(h\) is a Hermitian
pairing on \(X\), positive definite at every infinite place, with
\(h(X,X)\subseteq R\) and \(h(xa,yb)=a^*h(x,y)b\).
Set \(n=ed\), take \(T,H\) at rank \(n\), and put
\[
 K=\max(2T,2nrD),\qquad
 \mu_\tau(h)=\min_{0\ne x\in X}\tau(h(x,x)).
\]
For a positive integer \(s\), assume
\begin{equation}\label{eq:diag}
                  s h(x,x)\in\NN_R\qquad(x\in X).
\end{equation}
If
\begin{equation}\label{eq:hermitian}
  s\mu_\tau(h)\ge rD^2 n^2 K\qquad\text{or}\qquad
  s\ge 2rD^2 n K,
\end{equation}
there are \(g_j\in\Hom_R(X,R)\) with
\[
             s h(x,y)=\sum_{j=1}^H g_j(x)^*g_j(y)
                        \qquad(x,y\in X).
\]
The resulting map \(X\to R^H\) admits a right \(R\)-module retraction.

\smallskip
\noindent\textup{(ii)}
Let \(L\) be a positive definite integral lattice of scale one,
rank \(u\ge1\), determinant \(\Delta\) and squared minimum \(a\).
For an integral source \(\Lambda\) of rank \(d\ge1\), take \(T,H\)
at rank \(d\) and put
\[
             T_L=\max(256u^2 a^2\Delta d,\,2aT).
\]
Require \(\Lambda\) to be even if \(L\) is even. Then \(\Lambda\)
embeds primitively into \(L^{\perp(10d+H)}\) if
\begin{equation}\label{eq:repeated}
  \mu(\Lambda)\ge d^2T_L\qquad\text{or}\qquad
  \Lambda=\sqrt{s}\,\Lambda_0,\quad s\in\Z,\quad s\ge dT_L,
\end{equation}
where \(\Lambda_0\) is integral in the second alternative.
\end{mainthm}

Classical representation theorems already allow target ranks linear
in the source rank at a sufficiently large minimum. Hsia, Kitaoka and
Kneser \cite{HKK} prove local-to-global results in target rank at least
\(2d+3\), with further hypotheses for primitive and congruence
conditions. Kitaoka \cite{KitaokaI,KitaokaII} treats local primitivity
and enlargement of the source in the ranges \(2d+1\) and \(2d\).
For Hermitian forms see Hsia and Prieto-Cox \cite{HPC}.
Einsiedler, Lindenstrauss, Mohammadi and Wieser
\cite[Theorem 1.3]{ELMW} give a primitive representation theorem in
codimension at least three under local primitive representability,
with minimum threshold \(C(k)\operatorname{disc}(Q_0)^{A(k)}\)
for a target \(Q_0\) of rank \(k\). Their theorem allows general targets.
For standard targets and for orthogonal sums of a fixed target, the
thresholds in Theorems~\ref{thm:embed} and~\ref{thm:lift} depend
explicitly and polynomially on the growing rank.
Section~\ref{sec:orders} proves a compression bound for sums of
Hermitian squares over orders with involution, including forms in the
additive span of the input on rationally free modules.
Section~\ref{sec:herm} finds a positive integral form in a prescribed
fiber of a trace projection, and Section~\ref{sec:target} solves a Gram
congruence before applying the primitive embedding theorem.

\subsection{Higher even powers}
For even \(m\), consider homogeneous forms in \(d\) variables which
are sums of \(m\)-th powers of integral linear forms. Their length
is the least number of summands, with each occurrence counted once.
Let \(\LL_{d,m}(H)\) be the greatest length among these forms whose
coefficients of \(X_i^m\) are at most \(H\). Write
\(\LL^{\rm all}_{d,m}(H)\) for the corresponding maximum when every
coefficient is bounded in absolute value by \(H\).

\begin{mainthm}[Higher powers]\label{thm:higher}
Let \(m\ge4\) be even. Define \(a_j,b_j\in\Z\) by
\[
        (4+\sqrt{15})^j=a_j+b_j\sqrt{15}\qquad(j\in\Z).
\]
For any finite \(J\subset\Z\), the decomposition
\[
                        \sum_{j\in J}(a_jX+b_jY)^m
\]
is unique up to permutation, signs of the linear forms and zero
terms. In particular the lengths are unbounded. For each fixed
\(d\ge2\) and \(m\) as above and all real \(H\ge1\),
\begin{equation}\label{eq:height}
   \log(2H)\ll_{d,m}\LL^{\rm all}_{d,m}(H)
      \le\LL_{d,m}(H)
      \le g(m)\binom{d+m-1}{m}\log_2(2H+1),
\end{equation}
where \(g(m)\) is the scalar Waring number.
\end{mainthm}

Over a field, length is usually defined with scalar weights. See
Reznick \cite{Reznick}. For higher Pythagoras numbers of polynomial rings
see Kowalczyk and Vill \cite{KV} and Kowalczyk \cite{Kowalczyk}.
The construction in \cite[Theorem 1.2 and its proof]{Kowalczyk}
already yields integral polynomials of increasing degree with
unbounded even-power length. Here the degree stays fixed, and after
setting \(X=1\) every summand is affine. The logarithmic
upper order follows from the integer-cone support principle of
Eisenbrand and Shmonin \cite{ES,Shmonin} and the Hilbert--Waring
theorem \cite{Hilbert}. The box count in \eqref{eq:height} makes this
explicit. The lower bound needs control of the coefficient growth in
the unique decompositions. In degree four the pure moment along one
real embedding admits large collisions, so a second moment is
essential.

\section{A lower bound from pair incidences}\label{sec:lower}

\subsection{The signed count}
For an integer \(L\ge1\) the number of integral Grams of trace \(L\)
in \(d\) variables admitting at most \(H\) rows is at most
\begin{equation}\label{eq:signed}
       2^L\binom{Hd+L}{L}\le [6(1+Hd/L)]^L.
\end{equation}
Indeed, pad each factor \(B\) to \(H\) rows. Integrality gives
\(\sum |B_{ij}|\le\sum B_{ij}^2=L\). The absolute values and a
slack variable sum to \(L\), with at most \(L\) signs to assign.
Use \(\binom nk\le(\mathrm e n/k)^k\) and \(2\mathrm e<6\).
This counts even the row permutations separately and permits
cancellation at every off-diagonal entry. A count restricted to
nonnegative factors, as in completely positive rank
\cite[Section 4.2]{KLMS}, would not suffice. Other constraints
lead to different questions, including nonnegative integer rank
under shifts \cite{Voitle}, square integral isometries
\cite[Section 4]{FR}, and prescribed congruences \cite{Kim}.

\subsection{Recovering a family of subsets}
Put \(d=4^t\) with \(t\ge1024\) integral and let
\[
       s=7t,\qquad m=\floor{\frac{d^2}{128s^2}},\qquad
       H=\floor{m/256}.
\]
We have \(s^{64}\le2^t\) and \(d\ge512ts\). Both hold at \(t=1024\)
and persist since \((1025/1024)^{64}<2\) and
\((1025/1024)^2<4\). Thus
\begin{equation}\label{eq:sizes}
 m\ge d^2/(256s^2),\qquad ms\ge2td,\qquad d\ge256s .
\end{equation}

\begin{lemma}\label{lem:recover}
Take \(m\) independent uniform \(s\)-subsets \(X_i\) of
\(\{1,\ldots,d\}\), allowing repetition. Join two vertices when
some \(X_i\) contains both. With probability greater than \(1/2\)
the \(X_i\) are distinct and are precisely the \(s\)-cliques.
\end{lemma}

\begin{proof}
Fix a candidate \(S\) of size \(s\) and \(f\) test pairs in \(S\).
For a fresh draw \(X\) put \(r=|X\cap S|\). Count the test pairs
inside \(X\) by \(Z\), setting \(Z=0\) when \(r\) exceeds a cutoff.
Use either all pairs with cutoff \(\floor{s/2}\), or the cross
pairs of a split \(S=A\sqcup B\), with \(a=|A|>s/2\),
\(b=|B|\ge1\) and cutoff \(a\). For \(r\ge3\),
\(Z\le(s/4+2)(r-2)\). Indeed in the two cases before truncation
we use, respectively,
\[
 \frac{\binom r2}{r-2}=\frac{r+1}{2}+\frac1{r-2},\qquad
 \frac{r^2}{4(r-2)}=\frac r4+\frac12+\frac1{r-2}.
\]
A specified \(r\)-subset lies in \(X\) with probability at most
\((s/d)^r\), by sampling without replacement within a draw.
For \(r\le1\) the increment \(2^Z-1\) vanishes. For \(r=2\) its
contribution to \(m\,\mathbb E(2^Z-1)\) is at most
\(mf(s/d)^2\le f/128\). For each \(r\ge3\) the contribution is
at most
\[
 m\binom sr(s/d)^r2^{(s/4+2)(r-2)}
 \le s^{2r}d^{2-r}2^{(7t/4+2)(r-2)}
 \le 2^{-t(r-2)/8},
\]
using \(\log_2 s\le t/64\) and \((4t-64)(r-2)\ge tr\).
The geometric tail sums to less than one. By independence and
Markov's inequality, for \(M\le m\) fresh draws,
\begin{equation}\label{eq:test}
 \Pr\left(\sum_{i=1}^M Z_i\ge f\right)
 \le 2^{-f}(\mathbb E\,2^Z)^M\le 2^{-63f/64+2},
\end{equation}
where \(1+x\le2^{2x}\) for \(x\ge0\).

Call a clique extra if it is none of the draws. If every intersection
with an extra \(S\) has size at most \(s/2\), all pairs must be
covered in the first test. The union bound over \(S\) costs at most
\(2^{2ts-63\binom s2/64+2}\le2^{-t}\).

Otherwise sum over the labels \(i\) that could realize a largest
intersection, allowing ties. Condition only on \(X_i=x\).
For each \(1\le b<s/2\) there are at most \((sd)^b\) candidates
\(S\) differing from \(x\) by \(b\) deletions and \(b\) additions.
Take \(A=S\cap x\) and \(B=S\setminus x\). On the event in question
no other draw meets \(S\) in more than \(a=s-b\) points and the
\(ab\) cross pairs must all be covered by those draws. Thus this
event implies the truncated test in \eqref{eq:test}. The test alone
uses the original \(m-1\) independent draws, without conditioning on
maximality. Paying at most \(d^2\) for the label, the base-two
logarithm of the probability bound for this \(b\) is at most
\[
 (4+2b)t+b\log_2 s-63ab/64+2\le-tb/2.
\]
Indeed \(ab-(4+2b)t-(t-1)b=(b-1)(4t-b)\ge0\) even at \(b=1\),
and \(b\log_2s+ab/64\le tb/8\).

Finally repetitions cost at most
\(m^2/\binom ds\le d^4(s/d)^s\le2^{-t}\). The failure probability
is at most \(2^{1-t}+1/(2^{t/2}-1)<1/2\).
\end{proof}

\begin{proof}[Proof of \eqref{eq:growth} and the exponent in Theorem~\ref{thm:waring}]
For every successful list form the positive definite matrix
\[
       G=I_d+\sum_{i=1}^m\mathbf1_{X_i}\mathbf1_{X_i}\tp .
\]
Its trace is \(L=ms+d\). The positive off-diagonal graph of \(G\)
recovers the unordered family, so at most \(m!\) successful lists
give the same \(G\). Since \(m\le 2^{4t}\le2^s\), the number of
distinct Grams is at least
\[
              \frac{\binom ds^m}{2m!}\ge \frac12(d/(2s))^{ms}.
\]
By \eqref{eq:signed} the number admitting at most \(H\) rows is
bounded above by
\[
 [6(1+d/(256s))]^L\le(d/(16s))^{ms+d}\le(d/(8s))^{ms},
\]
since \(d^d=2^{2td}\le2^{ms}\) by \eqref{eq:sizes}.
The latter count is strictly smaller. Integrality of length gives
\(g_{\Z}(4^t)>m/256\ge d^2/(65536s^2)\).
For general dimension \(D\ge4^{1024}\), take \(t=\floor{\log_4 D}\)
and append an identity block. Restriction of columns recovers the
old Gram. As \(4^t>D/4\) and \(s\le(7/2)\log_2D\), this gives
\eqref{eq:growth} with \(65536\cdot16\cdot49/4=12845056\).
Together with the upper bound proved in Section~\ref{sec:trace},
the two logarithms are \(2\log D+O(\log\log D)\), proving the limit.
\end{proof}

\subsection{What fixed uniformity gives}
Bresler, Guo and Polyanskiy \cite[Theorems 1.3 and 2.1]{BGP}
prove exact reconstruction of random uniform hypergraphs from
their graph projections in a sparse range. Morgan and Guo
\cite[Theorem 1.1]{MG} bound relative expected error in a
heterogeneous model. For clarity, the exponent lower bound alone
also follows by combining the former result with \eqref{eq:signed}.

Fix \(k\ge8\), put \(N_0=\binom nk\), and take independent edges
with probability \(p=n^{-k+1+\delta}\), \(\delta=1-4/k<(k-3)/k\).
With probability tending to one, exact decoding in \cite{BGP}
succeeds and the edge count lies between \(N_0p/2\) and \(2N_0p\),
since its variance is at most its mean. Fix the decoder's random
bits if needed. Conditioning on the count, some layer
\(m\asymp_k n^{2-4/k}\) has at least half its members correctly
decoded. Those members have distinct projections. Adding identity
rows gives Grams of trace \(L=km+n\) with logarithmic count at least
\[
 \log\left(\tfrac12\binom{N_0}m\right)
 \ge (k-2+4/k+o(1))m\log n .
\]
For \(H=\floor{n^{2-6/k}}\), \eqref{eq:signed} gives logarithmic
count at most \(L\log(6(1+Hn/L))\le(k-2+o(1))m\log n\).
Thus \(g_{\Z}(n)>n^{2-6/k}\) eventually for every fixed \(k\).
Take the lower limit in \(n\) before letting \(k\) grow.
This deduction adds the signed comparison to the recovery theorem.
The fixed-\(k\) asymptotic gives no uniform estimate at
\(k\asymp\log n\), which is the point of Lemma~\ref{lem:recover}.

\section{A primitive integral Gram factor}\label{sec:construction}

In this section we prove part~(1) of Theorem~\ref{thm:embed}.
Section~\ref{sec:digits} bounds the total number of digits needed to
clear a sequence of pivots, and Section~\ref{sec:round} chooses the
remaining entries of each block so that every later pivot stays
positive. Throughout, adjoints and operator inequalities refer to the
original Euclidean metrics.

\subsection{The dual basis and the number of digits}\label{sec:digits}
Recall the cube bound for any Euclidean lattice \(U\) of rank \(\ell\),
\begin{equation}\label{eq:cube}
                   \mu(U)\le\ell(\det U)^{1/\ell}.
\end{equation}
Indeed, a cube of volume greater than the covolume contains two
distinct points congruent modulo \(U\), by integrating the number
of translates covering a point of a fundamental domain. Take their
difference and decrease the side length to
\((\det U)^{1/(2\ell)}\).

For the successive choices of \(y_j\), assume the preceding vectors
extend to a lattice basis. The other basis vectors project to a
basis of a lattice. A shortest nonzero vector of that lattice is
primitive, so it extends to a basis by integer elementary operations.
Lifting gives the induction step.

\begin{lemma}\label{lem:record}
For the projected shortest basis one has
\begin{equation}\label{eq:record}
                       \prod_{j=1}^d\frac{q_j}{z_j}\le d^d .
\end{equation}
If \(v_1,\ldots,v_d\) is the primal basis defined by
\(\la v_i,y_j\ra=\mathbf1_{i+j=d+1}\), the squared orthogonalized
length at \(i=d+1-j\) is \(1/z_j\).
\end{lemma}

\begin{proof}
Start a block at \(j=1\) and at each strict increase of \(q_j\).
For a block of length \(\ell\) with common value \(q\), project
its vectors off the span preceding the block. Their lattice has
squared minimum \(q\), since its first vector is shortest in the
whole projected lattice. Its determinant is the product of the
\(z_j\) in the block. Thus \(q^\ell\le\ell^\ell\prod z_j\) by
\eqref{eq:cube}. Multiplication gives \eqref{eq:record}.

The orthogonal complement of the span of \(v_1,\ldots,v_{i-1}\)
is spanned by \(y_1,\ldots,y_j\). The projection of \(v_i\) there
pairs to zero with the first \(j-1\) vectors and to one with \(y_j\).
It is \(\wh y_j/z_j\).
\end{proof}

The use of radix expansions and four squares to clear a row and
column of an integral Gram matrix goes back at least to Ducas,
Galbraith, Prest and Yu \cite[Section 4.1, Lemma 5 and Algorithm 2]{DGPY}.
Their matrix bounds for shifted inputs involve the supplied
coordinates. A lattice minimum alone gives no such spectral control
in a given basis. For example a shear by
\(\left(\begin{smallmatrix}1&N\\0&1\end{smallmatrix}\right)\)
takes \(cI_2\) to a Gram of determinant \(c^2\) and trace
\(c(N^2+2)\) without changing its minimum \(c\). We choose the
radix from the dual basis, varying it with the pivot.

\begin{lemma}\label{lem:digits}
Use \eqref{eq:table}. Suppose \(q_d\le1/T\). At step \(i=d+1-j\) let \(p\) be any
positive integer with \(p\le1/z_j\), and set
\begin{equation}\label{eq:radix}
        R_j=\frac1{M q_j},\qquad
        b=\max(2,\floor{\sqrt{R_j}}).
\end{equation}
There is a vector \(x\in\Z^h\) with \(x_1=1\), \(x\tp x=p\),
such that \(\ker_{\Z}(x\tp)\) has a basis of vectors \(k_u\)
with
\[
            \norm{k_u}^2\le b^2+1,\qquad (b^2+1)q_j\le5/M .
\]
The sum of the dimensions \(h\) over any prefix of the steps
is at most \(H\).
\end{lemma}

\begin{proof}
We have \(R_j\ge1\), \(R_j\le4b^2\), and \(b^2+1\le5R_j\).
Divide \(p-1\) by \(b^2\), take one plus the remainder as the
digit, and repeat on the quotient while positive. This gives
\(p=\sum_{a=0}^{k-1}c_a b^{2a}\) with \(1\le c_a\le b^2\).
At place \(a\), insert \(b^a\), followed by \(b^a\) times each
nonzero entry of a four-square representation of \(c_a-1\).
Lagrange's theorem gives such a representation including the
case of zero. The resulting \(x\) has the asserted first entry
and norm. For \(u>1\) one has \(x_u=m_u x_{\pi(u)}\) with
\(\pi(u)<u\) and \(|m_u|\le b\). Thus
\[
                     k_u=e_u-m_u e_{\pi(u)}\qquad(2\le u\le h)
\]
are in the kernel. Eliminating coordinates in decreasing order
proves both generation and independence over \(\Z\).

We have \(h\le5(1+\log_{b^2}p)\) and, by \eqref{eq:radix},
\[
             p\le M R_j(q_j/z_j)\le4M b^2(q_j/z_j).
\]
For any common lower bound \(b\ge B\ge2\), summing gives
\begin{equation}\label{eq:number}
 \sum h\le 5d\bigl(2+\log_{B^2}(4Md)\bigr).
\end{equation}
Indeed the terms \(\log_{B^2}(q_j/z_j)\) are nonnegative, and
their full sum is at most \(d\log_{B^2}d\) by \eqref{eq:record}.
For the first line of \eqref{eq:table}, take \(B=2\). Then
\(\log_2(4Md)\le14+3L_d\) and \(5(18+3L_d)/2\le64L_d\).
For the second line \(R_j\ge B_0^2\), so \(B=B_0\) gives
\(\log_{B^2}(4Md)\le t\). The estimate \eqref{eq:number} applies as soon as the
current pivot is known, independently of future pivots.
\end{proof}

\begin{lemma}[Shorter pivot]\label{lem:short}
Under \eqref{eq:short}, assume \(q_d\le1/T\) and take \(p,b\)
as in \eqref{eq:radix} and Lemma~\ref{lem:digits}. There is a
vector \(x\in\Z^h\) with \(x_1=1\), \(x\tp x=p\), such that
its integral orthogonal kernel has a basis with orthogonalized
squared lengths \(\kappa_i\le17b^2\). In particular
\(\kappa_i q_j\le17/M\). Every prefix uses at most \(H\) rows.
\end{lemma}

\begin{proof}
Now \(b\ge B_1\ge4\) and \(b^2\le R_j<(b+1)^2\le4b^2\).
Choose \(a\) by
\[
       b^{2a-2}\le p<b^{2a},\qquad p\le4M b^2 q_j/z_j .
\]
Start with \(x_1=1\) and \(x_i=\floor{b^{i-1}/2}\) for
\(2\le i\le a\). When \(a\ge3\), increase each of \(x_2,x_3\)
by zero or one to make the remainder \(p-\sum_{i=1}^a x_i^2\)
equal to \(1\) or \(2\bmod4\). Indeed the two square residues
can be chosen independently in \(\{0,1\}\), and subtracting
\(0,1\) or \(2\) from any residue reaches the required set.
The prefix satisfies
\(b^{i-1}/4\le x_i\le3b^{i-1}/4\) for \(2\le i\le a\).
For \(a\ge2\),
\[
 \sum_{i=1}^a x_i^2\le1+\frac9{16}\frac{b^{2a-2}}{1-b^{-2}}
       \le1+\frac35 b^{2a-2}\le b^{2a-2}\le p .
\]
For \(a=1\) the prefix has norm squared one. Append three squares
by Legendre's theorem when \(a\ge3\), as the remainder cannot have
the form \(4^u(8v+7)\). For \(a\le2\) append four squares by
Lagrange's theorem. Delete zero entries.

Set \(S_i=\sum_{l\le i}x_l^2\). Since \(x_1=1\), the vectors
\(k_i=e_i-x_i e_1\), \(2\le i\le h\), form a basis of the full
integral kernel, by reading the last \(h-1\) coordinates. The
previous kernel vectors span the perpendicular to the preceding
prefix within its coordinates. Projecting \(k_i\) off them gives
\[
                        \kappa_i=1+x_i^2/S_{i-1}.
\]
For the second prefix entry use \(S_1=1\), and for subsequent
prefix entries \(x_i^2/S_{i-1}\le9b^2\).
Each appended square is less than \(b^{2a}\) and
\(S_{i-1}\ge b^{2a-2}/16\), also for \(a=1\).
This proves the claimed bound, including the empty kernel for
\(p=1\). It is the orthogonalized lengths that allow one to use
a single tail of squares.

For \(a\ge3\), \(b^{2(a-2)}\le4M q_j/z_j\), so
\[
              h\le a+3\le5+\log_{B_1^2}(4M q_j/z_j).
\]
For \(a\le2\) the same bound follows from \(h\le6\) and
\(B_1^2\le4M\), using \(4Md\le M^2\) and \(t\ge2\).
The logarithms of \(q_j/z_j\) are nonnegative.
By \eqref{eq:record} the sum over any prefix is at most
\(5d+d\log_{B_1^2}(4Md)\le(t+5)d\).
\end{proof}

\subsection{Choosing the integral columns}\label{sec:round}
Let \(V\) be the real span of \(\Lambda\). We first describe a
rounding step for a map from \(V\) to a Euclidean space \(E\).
Write \(k\otimes y\) for the map \(v\mapsto k\la y,v\ra\).
Suppose \(k_1,\ldots,k_a\) form a basis of \(E\), and
\(y_1,\ldots,y_b\) are independent in \(V\). We may change a
given map in \(E\otimes\operatorname{span}(y_1,\ldots,y_b)\)
by any integral combination of \(k_u\otimes y_l\).
For an orthonormal output basis, identify each row functional
with its representing vector \(w\in V\).

\begin{lemma}[Rounding one row]\label{lem:row}
Suppose \(\norm{\wh k_u}^2\norm{\wh y_l}^2\le\eta\) for all
\(u,l\), where hats indicate Gram--Schmidt orthogonalization.
Process the output axes \(\wh k_u/\norm{\wh k_u}\) in reverse order.
At each axis, given any positive semidefinite operator \(P\) on
\(V\), one can fix the corresponding row \(w\) with
\begin{equation}\label{eq:row}
                      \la Pw,w\ra\le\frac{\eta}{4}\tr P .
\end{equation}
Previously fixed rows are unchanged. The test \(P\) may be chosen
after those rows are known.
\end{lemma}

\begin{proof}
Order the tensors lexicographically, with \(u\) first. In the
Frobenius metric their orthogonalizations are
\(\wh k_u\otimes\wh y_l\), since expansion in these orthogonal
tensors is unitriangular. Subtract integer multiples of the
original tensors in reverse order. At axis \(u\), the row will be
\[
          w=\sum_{l=1}^b\epsilon_l u_l,\qquad
          u_l=\norm{\wh k_u}\,\wh y_l .
\]
In fact subtracting \(k_u\otimes y_l\) changes this row by
\(-u_l\) plus terms with smaller indices and leaves all rows with
larger indices fixed.

Let \(v\) be the sum of the terms already fixed in the row. If the
current coefficient has fractional part \(\theta\), we can leave
\(\epsilon_l=\theta\) or \(\theta-1\) by subtracting its floor or
ceiling. For an integer take zero. Write \(P[v]=\la Pv,v\ra\).
Choose the smaller score, breaking ties in favor of the floor.
The identity
\[
 (1-\theta)P[v+\theta u_l]+\theta P[v+(\theta-1)u_l]
        =P[v]+\theta(1-\theta)P[u_l]
\]
bounds the increase by \(P[u_l]/4\), regardless of the
coefficients yet to be processed. Since the \(u_l\) are orthogonal
of squared lengths at most \(\eta\), summing proves \eqref{eq:row}.
\end{proof}

For self-adjoint operators we use \(\prec\) for strict positive
definite order. Let \(S\) be the sum of \(ww\tp\) over the rows
already fixed, using orthonormal coordinates on \(V\). For
\(S\prec\lambda I\) write
\[
               \Phi_\lambda(S)=\tr(\lambda I-S)^{-1}.
\]
We recall the upper barrier argument of Batson, Spielman and
Srivastava \cite[Lemma 3.3]{BSS}, in the form needed for a row
of prescribed weight.

\begin{lemma}\label{lem:barrier}
Suppose \(\Phi_\lambda(S)\le C\) and \(S\prec\lambda I\).
Let \(\delta>0\), and suppose
\begin{equation}\label{eq:budget}
                     \frac{\eta}{4}(C+1/\delta)<1 .
\end{equation}
A row as in Lemma~\ref{lem:row} can be chosen so that
\[
  S+ww\tp\prec(\lambda+\delta)I,\qquad
  \Phi_{\lambda+\delta}(S+ww\tp)\le\Phi_\lambda(S).
\]
\end{lemma}

\begin{proof}
Put
\[
 A=(\lambda+\delta)I-S,\quad
 \Delta=\Phi_\lambda(S)-\tr A^{-1},\quad
 P=A^{-1}+\Delta^{-1}A^{-2}.
\]
Each eigenvalue \(a\) of \(A\) satisfies \(a>\delta\) and
\((a-\delta)^{-1}-a^{-1}\ge\delta a^{-2}\). Thus
\(\Delta\ge\delta\tr A^{-2}>0\). We have \(\tr P\le C+1/\delta\).
By Lemma~\ref{lem:row}, \(w\tp P w<1\). In particular
\(w\tp A^{-1}w<1\), so \(A-ww\tp\) is positive definite.
The rank-one inverse formula, verified by multiplication, gives
\[
 \tr(A-ww\tp)^{-1}
    =\tr A^{-1}+\frac{w\tp A^{-2}w}{1-w\tp A^{-1}w}
    \le\tr A^{-1}+\Delta .
\]
This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:embed}\textup{(1)}]
Use the primal basis of Lemma~\ref{lem:record}. At the start of
step \(i=d+1-j\), the Gram remaining after subtraction of the
blocks already constructed is integral and zero in rows and columns
\(1,\ldots,i-1\). Write its active part as
\[
                        \begin{pmatrix}p&c\tp\\ c&D\end{pmatrix}.
\]
We maintain a sum \(S\) of row costs on the original space \(V\),
initially zero. The active quadratic form at coordinates
\(a_i,\ldots,a_d\) is
\begin{equation}\label{eq:minimize}
 \min_{a_1,\ldots,a_{i-1}\in\R}\la (I-S)v,v\ra,
                 \qquad v=\sum_{k=1}^d a_k v_k .
\end{equation}
As long as \(0\preceq S\prec I\), this form is positive definite.
Taking \(a_i=1\) and later coordinates zero, and comparing with
\(S=0\), gives \(0<p\le1/z_j\).

Choose \(x\) by Lemma~\ref{lem:digits} or Lemma~\ref{lem:short}
as appropriate, and seek a block of columns
\([\,0\ \ x\ \ Y\,]\), with the first \(i-1\) columns zero and
\(x\tp Y=c\tp\). Start with \(Y=e_1c\tp\). Define a map
\(W:V\to x^\perp\) by setting it equal to zero on
\(v_1,\ldots,v_i\) and giving it the trailing columns
\[
                              Y-xc\tp/p .
\]
The Gram of the new block cancels the pivot row and column,
leaving the trailing matrix
\begin{equation}\label{eq:schur}
                 D-cc\tp/p-\big(\la Wv_k,Wv_l\ra\big)_{k,l>i}.
\end{equation}
Indeed \(Y\) is the sum of its parts along \(x\) and perpendicular
to \(x\). Replacing \(S\) by \(S+W^*W\) in \eqref{eq:minimize}
and minimizing also over \(a_i\) gives exactly \eqref{eq:schur}.
The new cost is independent of all the variables minimized out,
and the minimum in the pivot variable subtracts \(cc\tp/p\).
This proves the invariant and explains why we accumulate costs
on the original space.

The possible changes of \(W\) have integral basis \(k_u\otimes y_l\)
for \(2\le u\le h\), \(1\le l<j\). Indeed each trailing column
can be changed independently by a kernel vector, and the indicated
\(y_l\) are its coordinate functionals in reverse order.
For \eqref{eq:table} the orthogonalized tensor lengths squared
are bounded by \((b^2+1)q_j\le5/M\). For \eqref{eq:short}
the bound is \(\kappa_u q_j\le17/M\). In each case apply
Lemmas~\ref{lem:row} and \ref{lem:barrier} successively with
\(\lambda_{\rm initial}=1/2\), \(C=2d\), and
\[
 \begin{array}{c|cc|c}
 &\eta&\delta&(\eta/4)(C+1/\delta)\\ \hline
 \eqref{eq:table}&5/M&4/M&(5/4)(2d/M+1/4)\\
 \eqref{eq:short}&17/M&16/M&(17/4)(2d/M+1/16)
 \end{array}
\]
Both entries in the last column are strictly below one. The initial
potential is \(2d\). Each output axis contributes a row \(w\),
and the outer products sum to \(W^*W\). An empty trailing space
contributes only zero rows.

A block uses at most \(h-1\) barrier steps and \(h\) integral rows.
The corresponding pivot lemma bounds every prefix, including the
block just started. For \eqref{eq:table}, \(64H\le M\) gives
\(\lambda\le1/2+4H/M\le9/16\). For \eqref{eq:short},
\(\lambda\le1/2+16H/M=1/2+16/2^{20}<1\).
Thus \(S\prec I\) throughout. This justifies the next positive
pivot in \eqref{eq:minimize} and completes the induction. Gram
subtraction has used only integer entries. At the end the residual
vanishes. The first row of each block, taken in order, gives an
upper unitriangular minor. A unimodular change back to the given
basis preserves its absolute determinant. Projection onto these
rows followed by the inverse minor is an integral left inverse.
Pad with zero rows if necessary.
\end{proof}

\subsection{Rational decisions and bit complexity}\label{sec:bits}
Let \(G\) be the Gram in the chosen primal basis, and \(C_0\) the
bilinear matrix of the accumulated cost, so \(S\) in that basis is
\(G^{-1}C_0\). Row functionals have metric \(G^{-1}\). With
\[
                     J=((\lambda+\delta)G-C_0)^{-1},
\]
the shifted trace is \(\tr(JG)\) and the score for a row functional
\(f\) is \(f(J+JGJ/\Delta)f\tp\). Orthogonalize without normalizing.
For a row written \(\norm{\wh k_u}f_0\) only the rational multiplier
\(\norm{\wh k_u}^2\) enters the score and the bilinear cost.
Thus both inverse traces and every comparison are rational.
The floors and ceilings in the radix formulas use integer powers.

\begin{proposition}\label{prop:bits}
For \eqref{eq:table}, at the small threshold or for fixed \(t\),
given a compatible
projected shortest basis and four-square witnesses for the digits
as they arise, the construction in part \textup{(1)} has deterministic
bit cost polynomial in \(d\) and the bit length of the supplied data.
\end{proposition}

\begin{proof}
There are at most \(H\) output axes and at most \(dH\) scalar
decisions. Each completed residual lies between zero and \(G\)
in positive semidefinite order, so all its entries are bounded
in absolute value by \(\max_i G_{ii}\). Each pivot coordinate has
absolute value at most \(\sqrt p\). The Gram--Schmidt projections
within one block are ratios of minors of rational matrices of
polynomial dimension and bit size. Clearing denominators and using
the determinant bound shows that these ratios have polynomial bit
size.

During the reverse sweep the current coefficient is a fixed
rational linear functional of the current translate. Each subtracted
integer is bounded by one plus the absolute value of this coefficient.
If \(\mu\) bounds the absolute Gram--Schmidt coefficients of the
\(k\) tensors, this quantity grows by a factor at most \(1+k\mu\) per
subtraction, so bit lengths grow additively by \(O(\log(1+k\mu))\) per
step. Each subtraction therefore increases the bit length of the
entries by at most a polynomial, since the original translate's
denominator remains available when subtracting integral tensors.
There are polynomially many subtractions. Store the individual
bilinear row costs and form their sum anew. Even the product of
their denominators has polynomial bit length. Recompute the
inverses by rational elimination from this sum, so the denominators
of earlier inverses do not enter as input to subsequent inversions.
The same minor bound now applies to each score.
\end{proof}

For \eqref{eq:table}, enumeration of the shortest projections and
of four-square witnesses gives a terminating deterministic procedure
without auxiliary data. The same rational comparisons apply to
\eqref{eq:short}, with an additional three-square search when
\(a\ge3\) in Lemma~\ref{lem:short}. Proposition~\ref{prop:bits} leaves open a polynomial-time
construction from an arbitrary Gram matrix alone.

\begin{example}[A strictly non-nearest decision]\label{ex:far}
Consider the small threshold at \(d=3\) and the integral Gram
\[
           G=\begin{pmatrix}
             152917&100&0\\
             100&2000000&3413320\\
             0&3413320&10000000
           \end{pmatrix}.
\]
Write \(p=152917\), \(z=3413320\) and \(f=2000000-10000/p\).
Then \(G=R\tp D R\) with
\[
 D=\operatorname{diag}(p,f,10^7-z^2/f),\qquad
 R=\begin{pmatrix}1&100/p&0\\0&1&z/f\\0&0&1\end{pmatrix}.
\]
The diagonal entries increase strictly from \(p>36864=M\).
In the coordinates \(Rv\), a covector \(c\) has row \(cR^{-1}\).
After deleting final coordinates, the first nonzero entry of the
remaining row is still a nonzero integer for integral \(c\).
The last available coordinate covector attains the resulting
lower bound on the dual squared length at each step. This gives
the required flag.

The first radix is two. The pivot vector is
\((1,2,4,8,16,32,64,128,256,256)\tp\). Start with \(Y=e_1c\tp\)
as in the proof. In the orthogonal coordinates of metric \(D\),
the first two processed axes have squared lengths
\(k_1=152917/87381\) and \(k_2=87381/21845\).
Before multiplying by \(\sqrt{k_i}\), the first row and the
second row with the floor choice at the last decision are
\[
 \begin{split}
 v_1&=(0,-25600/152917,43690496/152916995),\\
 v_2&=(0,-25600/87381,\theta),\qquad
 \theta=6681019576832/13362039940095<1/2 .
 \end{split}
\]
These entries follow by projecting the \(u\)-th relation onto
the perpendicular of the preceding ones. In its first \(u\)
coordinates that projection is
\[
       \left(-\frac{x_u}{\sum_{l<u}x_l^2}(x_1,\ldots,x_{u-1}),\,1\right).
\]
For the second decision in row two put \(C_0=k_1v_1\tp v_1\)
and \(\lambda=1/2+\delta\), with \(\delta=4/M\).
Use the above score formula with \(G\) replaced by \(D\) and
\(\Delta=\tr((\lambda D-C_0)^{-1}D)-\tr(JD)\). The scores
\(P_0,P_1\) of \(v_2,v_2-e_3\tp\) satisfy, by substitution,
\[
                25000000(P_0-P_1)>P_0+P_1>0 .
\]
The larger integer is strictly preferred. The full computation in
\texttt{verify\_certificates.py} uses pivots \(152917,1999997,4174616\)
and radices \(2,7,10\). It yields \(44\) rows, \(41\) axes including
\(15\) zero rows of the error maps, and exactly one non-nearest
choice in \(37\) decisions.
\end{example}

\section{Thresholds and the number of retained rows}\label{sec:trace}

\subsection{The projected dual}
For a projected shortest basis of the dual, let
\[
    V_j=\operatorname{span}(y_1,\ldots,y_{j-1})^\perp,\qquad
    U_j=\Lambda\cap V_j,\qquad \ell=d+1-j .
\]
Projection of \(\Lambda^*\) onto \(V_j\) has dual \(U_j\) in that
space. Indeed, for \(x\in V_j\), pairing with the projection is
the same as pairing with the original vector. The lattice \(U_j\)
is primitive of rank \(\ell\), with basis \(v_1,\ldots,v_\ell\).
Applying \eqref{eq:cube} twice yields
\begin{equation}\label{eq:dual}
       z_j=\mu(U_j^*)\le\ell(\det U_j)^{-1/\ell}
                    \le\frac{\ell^2}{\mu(\Lambda)} .
\end{equation}
This estimate is geometric and needs no integrality. In particular
either \(\mu(\Lambda)\ge d^2T\) or the bound
\(\det U\ge(dT)^\ell\) for all sublattices of positive rank
\(\ell\) implies \(q_d\le1/T\).

\begin{proof}[Proof of Theorem~\ref{thm:embed}\textup{(2)--(3)}]
The minimum assertion follows at once. For
\(\Lambda=\sqrt s\,\Lambda_0\) with \(\Lambda_0\) integral, every
rank-\(\ell\) sublattice has determinant at least \(s^\ell\),
since division by \(\sqrt s\) gives a positive integral Gram
determinant. Hence \(s\ge dT\) suffices.

For a possibly singular \(G\) write it as a real Gram of columns.
Their integral span is discrete, since every nonzero element has
positive integral squared length. In a basis of the full column
lattice write \(G=C\tp G_0 C\), with \(G_0\) positive definite
integral of rank \(d\) and the columns of \(C\) generating \(\Z^d\).
If \(B_1\tp B_1=sG_0\), take \(B=B_1C\). Its image equals that
of \(B_1\), so primitivity is preserved even with redundant columns.
Rank zero takes no rows.

If \(d\le s\) is a failing rank, the first line of
\eqref{eq:table} forces \(s<4096d^2L_d\le4096d^2L_s\).
For \(d>s\) the strict inequality in \eqref{eq:phi} is immediate.
For \eqref{eq:short} use \(B_1\le4(4Md)^{1/(2t)}\) with \(M\)
linear in \(d\) for fixed \(t\). Finally \(B_0\) in the parameter table is at most
\(2(16384td^2)^{1/(2t)}\), which gives the asserted powers of \(d\).
\end{proof}

\subsection{Restriction and descent}
The coordinate functionals of a lattice in \(I_N\) give a eutactic
star on its real span. The following use of the identity
\cite[Theorem 7.2 and Lemma 7.3]{YY} keeps track of the number of
coordinates that survive restriction.

\begin{lemma}\label{lem:support}
Let \(\Lambda\subset I_N\), with coordinate functionals \(f_i\).
For any sublattice \(U\subseteq\Lambda\) of rank \(\ell>0\),
\begin{equation}\label{eq:support}
              \#\{i:f_i|_U\ne0\}\le\frac{\ell}{\mu(U^*)}.
\end{equation}
\end{lemma}

\begin{proof}
Represent the restrictions to the real span of \(U\) by vectors
\(a_i\), necessarily in \(U^*\). The identity
\(\sum_i\la a_i,x\ra^2=\norm{x}^2\) gives, by polarization and trace,
\[
                \sum_i a_i a_i\tp=I_\ell,\qquad
                \sum_i\norm{a_i}^2=\ell .
\]
Each nonzero summand in the latter sum is at least \(\mu(U^*)\).
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:waring}]
We induct on the rank \(r\) of the column lattice
\(\Lambda\subset I_N\) of the given matrix. The case \(r=0\) is
immediate. For \(r>0\) put \(M_r=4096rL_r\), so \(W(r)=rM_r\).
Choose the projected shortest basis of \(\Lambda^*\).
If every \(z_j\le1/M_r\), Theorem~\ref{thm:embed} realizes the
lattice in \(64rL_r\le W(r)\) coordinates. Apply that isometry to
the original columns.

Otherwise take any \(j\) with \(z_j>1/M_r\). On \(U=U_j\) of
rank \(\ell=r+1-j\) the squared dual minimum is exactly \(z_j\).
Keep every original row whose corresponding coordinate is nonzero
on \(U\). By Lemma~\ref{lem:support} their number is at most
\(\ell/z_j<\ell M_r\). Projection to the remaining coordinates
annihilates \(U\), so its image on \(\Lambda\) has rank
\(r'\le r-\ell\). Apply the induction hypothesis to the projected
columns in their own Euclidean metric. This uses \(W(r')\) rows,
with any new dual basis computed in the image lattice.

The original Gram is the sum of the Grams on these two sets of
coordinates. Keeping whole rows preserves every mixed entry, and
\[
             \ell M_r+W(r')\le(\ell+r')M_r\le rM_r .
\]
This proves the bound on the actual rank, and \(r\le d\) gives the
stated uniform bound. In particular a failure at the first dual
vector allows us to apply \eqref{eq:support} to the entire lattice.
\end{proof}

\section{Orders attaining the bilinear bound}\label{sec:extreme}

\subsection{Uniqueness after a block shear}
The Gram \(I_4\) has length four, but restriction to products gives
\[
 (X_0^2+X_1^2)(Y_0^2+Y_1^2)
  =(X_0Y_0+X_1Y_1)^2+(X_0Y_1-X_1Y_0)^2 .
\]
This polynomial has length two, as setting \(X=(1,0)\) rules out
one square. Even the same change of \(Y\)-coordinates on both blocks
preserves the identity. We use distinct changes on the blocks.

\begin{proof}[Proof of the bilinear part of Theorem~\ref{thm:extreme}]
Let \(G\) be integral symmetric positive semidefinite of size \(re\).
Write \(z=X\otimes Y\) as a column with consecutive blocks \(X_iY\)
for \(0\le i<r\). Let \(N\) be the \(e\)-by-\(e\) shift with ones
immediately above the diagonal. Set
\[
 M=\max_a G_{aa},\quad t=4M+1,\quad T_i=I_e+itN,\quad
 T=\operatorname{diag}(T_0,\ldots,T_{r-1}).
\]
Here \(i\) is the block index. The unitriangular matrices \(T_i\)
have integral inverses. Suppose an integral positive semidefinite
Gram \(D\) gives the same polynomial \(z\tp Dz=z\tp T\tp GTz\).
Then \(K=T^{-\mathsf T}DT^{-1}\) is again integral and positive
semidefinite. Comparing coefficients of \(X_i^2\) gives
\(T_i\tp(K_{ii}-G_{ii})T_i=0\) by symmetry. Thus the diagonal
blocks agree. Every entry of \(K\) and \(G\) has absolute value at
most \(M\), by the two-coordinate principal minors. This includes
singular Grams, and proves uniqueness at once if \(M=0\) or \(r=1\).

For \(i<j\), put \(H=K_{ij}-G_{ij}\). The coefficient of \(X_i X_j\)
gives
\[
                 T_i\tp H T_j+T_j\tp H\tp T_i=0 .
\]
Modulo \(t\) this says \(H+H\tp\equiv0\). Each \(|H_{ab}|\le2M\),
so all entries of \(H+H\tp\) have magnitude at most \(4M<t\).
Hence \(H\tp=-H\) over the integers, already enough when \(e=1\).
Substitution cancels the constant and quadratic terms in \(t\),
leaving
\[
                     (i-j)t(N\tp H-HN)=0.
\]
The last coordinate vector \(v\) is cyclic for \(N\). Since
\(N\tp H=HN\), for \(0\le a,b<e\) we have
\[
 (N^av)\tp HN^bv=v\tp HN^{a+b}v=(N^bv)\tp HN^av .
\]
Thus the skew pairing is symmetric on a basis and vanishes.
This proves \(K=G\) and \(D=T\tp GT\). The same shear works for
all \(G\) with the given diagonal cap.

For \(G=A\tp A\) consider the polynomial \(\norm{ATz}^2\).
A competing bilinear decomposition with row matrix \(C\) provides
such a \(D=C\tp C\). Therefore \(CT^{-1}\) is an integral factor
of \(G\). Conversely right multiplication by \(T\) takes any factor
of \(G\) to a decomposition, preserving the number of rows. Applying
this to a Gram of maximal length proves \(B(r,e)\ge g_{\Z}(re)\).
The reverse inequality is \eqref{eq:bridge}.
\end{proof}

It remains to preserve the bilinear length on specialization at a
basis of an order. There are always quadratic relations at each
individual basis in degree \(e>1\). We bound all competitors for
a fixed polynomial before passing to the limit.

\subsection{A criterion for preserving length}
Fix \(e\) and take a sequence of totally real orders of degree \(e\)
with integral bases \(\beta=(1,\beta_1,\ldots,\beta_{e-1})\tp\).
Number the embeddings \(\sigma_0,\ldots,\sigma_{e-1}\) and put
\[
 D_T=\operatorname{diag}(1,T^{-1},\ldots,T^{-1}),\qquad
 V=D_T(\sigma_j\beta_i)_{0\le j,i<e},\qquad \beta_0=1 .
\]

\begin{lemma}\label{lem:special}
Suppose \(T\to\infty\), both \(V\) and \(V^{-1}\) stay bounded,
and for every fixed nonzero integral homogeneous quadratic \(F\)
in \(e\) variables one eventually has \(F(\beta)\ne0\).
Then for every fixed integral sum \(P(X,Y)\) of bilinear squares,
eventually every decomposition of \(P(X,\beta)\) over the order
lifts to a decomposition of \(P(X,Y)\) over \(\Z\).
In particular \(g_R(r)=B(r,e)\) eventually for each fixed \(r\).
\end{lemma}

\begin{proof}
Write any competing linear forms as \(X\tp C_\nu\beta\) in the
given basis, with \(C_\nu\) integral. Let \(u_i\) be the coordinate
vectors of the \(X\)-space. Evaluation at \(u_i\) in all real
embeddings gives
\begin{align*}
 \sum_{\nu,i}\norm{VC_\nu\tp u_i}^2
 &=\sum_{i,j}(D_T)_{jj}^2 P(u_i,\sigma_j\beta)\\
 &=\sum_{i,j}P(u_i,(D_T)_{jj}\sigma_j\beta)=O_P(1).
\end{align*}
In the last sum the second arguments are the transposed rows of
\(V\). Multiplying the bound by \(\norm{V^{-1}}_{\rm op}^2\)
bounds \(\sum_\nu\norm{C_\nu}_F^2\) for the Frobenius norm,
independently of the number of summands. Every nonzero matrix
costs at least one, so deleting zeros leaves finitely many possible
lists. If \(\sum_\nu(X\tp C_\nu Y)^2\ne P(X,Y)\), the difference
has some nonzero integral quadratic coefficient in \(Y\) at a
monomial \(X_iX_j\). By hypothesis that coefficient eventually
does not vanish at \(\beta\). Take the maximum of the finitely
many thresholds. Applying this result to an extremizer for
\(B(r,e)\) proves equality in \eqref{eq:bridge}. The same reasoning
works for any fixed finite list of polynomials.
\end{proof}

In each application the first row of \(V\) is bounded and its
first entry is one. Below that entry the first column tends to zero
and the lower right block tends to a nonsingular matrix. Expanding
the determinant along the first column gives a uniform bound on the
inverse by cofactors, even when the first row does not converge.

\subsection{Orders in a fixed field}
Take an integral basis \(1,\omega_1,\ldots,\omega_{e-1}\) of
\(\OO_K\). Such a basis exists since \(1\) is primitive, as a
rational algebraic integer belongs to \(\Z\). Write
\(\omega=(\omega_i)_{i\ge1}\) as a column and set
\[
 a_i=\floor{m\sigma_0\omega_i},\qquad
 \beta_i=m\omega_i-a_i,\qquad T=m .
\]
This is an integral shear of the basis \(1,m\omega_i\) of
\(R_m=\Z+m\OO_K\). Its index in \(\OO_K\) is \(m^{e-1}\),
so \(R_m\) is nonmaximal for \(e,m>1\).
The lower right block tends to
\((\sigma_j\omega_i-\sigma_0\omega_i)_{j,i\ge1}\), invertible by
subtracting row zero from each other row of the original nonsingular
embedding matrix.

After multiplying by two if needed, a fixed quadratic relation has
the form
\[
 c+2v\tp(m\omega-a)+(m\omega-a)\tp A(m\omega-a)=0
\]
with integral \(c,v,A\) and \(A=A\tp\). Let \(z\) be the vector
of nonconstant coefficients of \(\omega\tp A\omega\) in the
original basis. Comparing those coefficients gives
\(m^2z+2mv-2mAa=0\). If this held along an unbounded subsequence,
division by \(m^2\) would give \(z=2A\sigma_0\omega\).
Independence of \(1,\sigma_0\omega_i\) over \(\Q\) forces each
row of \(A\) to vanish, then \(v=0\) and \(c=0\).
Lemma~\ref{lem:special} now applies along all positive integers
\(m\). Degree one is immediate.

\subsection{Cyclic maximal orders and the choice of conductors}
For \(e=2\) take distinct primes \(p\equiv1\bmod4\) tending to
infinity. Given a finite list, an odd prime divisor of four times
the square of its product plus one lies outside the list and
admits a square root of \(-1\). The real quadratic field of
conductor \(p\) has basis \(1,(1+\sqrt p)/2\) for its maximal
order. Subtract the floor at the first embedding from the second
basis element. Its conjugate is \(-\sqrt p+O(1)\), so the inverse
condition holds with \(T=\sqrt p\). Dividing any recurring
quadratic relation at that conjugate by \(p\) kills the coefficient
of the square in the limit. The remaining linear relation is trivial
by basis independence. This proves the assertion in degree two.

For \(e>2\) put \(\zeta=\exp(2\pi i/e)\), \(F=\Q(\zeta)\),
\(f=\varphi(e)\) and \(U_e=(\Z/e\Z)^\times\).
Write \(\rho_a(\zeta)=\zeta^a\) for \(a\in U_e\).
Use one complex coordinate per conjugate pair of embeddings of
\(F\), including the identity. We use the standard facts on
cyclotomic integers, splitting and ramification \cite[Chapter 2]{Wash}.

\begin{lemma}\label{lem:sieve}
In these coordinates prescribe arbitrary limiting directions on the
unit circles. There is a sequence \(\alpha\in\OO_F\) congruent to
\(1\bmod 2e\OO_F\) with all conjugate moduli tending to infinity
in those directions and with pairwise coprime positive squarefree
norms \(N=N_{F/\Q}(\alpha)\).
\end{lemma}

\begin{proof}
Fix open arcs and a bounded open box \(U\) of positive volume in
the real \(f\)-dimensional space, with closure avoiding every
coordinate hyperplane and directions in those arcs. Fix a multiple
\(M\) of \(2e\) and of all currently excluded primes. Count
\(\alpha\) in \(XU\) in the class \(1\bmod M\OO_F\), of index
\(M^f\). This prevents divisibility of the norm by any prime of \(M\).

At any remaining prime \(p\), the condition \(p^2\mid N\) depends
only on the class modulo \(p^2\OO_F\), since the norm is a
multiplication determinant. The identity
\(v_p(N)=\sum_{\mathfrak p\mid p}f_{\mathfrak p}v_{\mathfrak p}(\alpha)\)
shows that a bad point belongs to a prime of residue degree at least
two or to a product of two degree-one primes, allowing a square.
These at most \(f+f^2\) ideals contain \(p^2\OO_F\) and have index
at least \(p^2\). Thus the bad density is at most
\((f+f^2)/p^2\), and the good density is positive by the class of
one. The product of the good densities is positive. For fixed
cutoff \(Y\), the Chinese remainder theorem and lattice counting
in the dilated box give a main term at least \(cX^f\), with
\(c>0\) independent of \(Y\), and error \(o_Y(X^f)\).
Indeed, for each residue class only fundamental domains meeting
the boundary contribute to the error.

For each covering ideal \(I\), every nonzero difference \(v\in I\)
has \(p^2\le N(I)\le |N_{F/\Q}(v)|\le\norm v^f\).
Packing disjoint balls of radius \(p^{2/f}/2\) gives
\(O_U((1+X/p^{2/f})^f)\) points per ideal. A bad point in
\(XU\) requires \(p^2\le C_U X^f\), as zero is excluded. Hence
this bound is \(O_U(X^f/p^2)\). The tail over \(p>Y\) costs
\(O_U(X^f/Y)\). Choose \(Y\) large and then \(X\) large.
At each successive choice shrink the arcs, exclude the primes
already used and take \(X\) large enough for all moduli to grow.
No uniform estimate over the shrinking boxes is needed.
\end{proof}

For every \(p\mid N\) there is exactly one prime \(\mathfrak p_p\)
above \(p\) in \((\alpha)\), of degree one and exponent one.
Since \(p\nmid 2e\), the factors \(\Phi_b\) for \(b\mid e\) of
\(Z^e-1\) have disjoint roots modulo \(p\). Thus \(\zeta\) reduces
to a root of exact order \(e\) in \(\F_p\), so \(p\equiv1\bmod e\)
and \(p\) splits completely. Multiplication by \(\alpha\) is the
identity modulo \(2e\), whence \(N\equiv1\bmod 2e\).

\subsection{Periods as a basis of the maximal order}
Define \(\chi_p:\F_p^\times\to\la\zeta\ra\) and the product
character \(\chi\) on \((\Z/N\Z)^\times\) by
\begin{equation}\label{eq:local}
 \chi_p(x)\equiv x^{-(p-1)/e}\pmod{\mathfrak p_p},\qquad
 \chi=\prod_{p\mid N}\chi_p .
\end{equation}
Reduction identifies \(\la\zeta\ra\) with the subgroup of order
\(e\), so each character is onto. Every power \(1\le h<e\)
is nontrivial at every \(p\mid N\), including nonunit \(h\bmod e\).
We have \(\chi(-1)=1\), automatically for odd \(e\). For even
\(e\), write \(p=1+eu_p\). Since \(2e\mid e^2\),
\(N\equiv1+e\sum u_p\bmod 2e\), so the local signs
\((-1)^{u_p}\) multiply to one.

Put \(\zeta_N=\exp(2\pi i/N)\) and
\(K=\Q(\zeta_N)^{\ker\chi}\). This field is cyclic of degree \(e\)
and totally real, since complex conjugation lies in the kernel.
The inertia at \(p\mid N\) is the full \(p\)-factor in the Chinese
remainder decomposition. Indeed the \(p\)-cyclotomic field is
totally ramified and the complementary cyclotomic field unramified
there. The inertia maps onto the quotient. Thus every \(p\mid N\)
ramifies in \(K\), whose conductor divides the squarefree \(N\)
and therefore equals \(N\). Disjoint ramification sets distinguish
the fields.

Define the periods and their Fourier coefficients by
\[
 \eta_i=\sum_{\substack{x\in(\Z/N\Z)^\times\\\chi(x)=\zeta^i}}\zeta_N^x,
 \qquad \tau_h=\sum_{i\bmod e}\zeta^{hi}\eta_i .
\]
At a prime \(p\) the powers \(\zeta_p,\ldots,\zeta_p^{p-1}\)
form an integral basis since \(1=-\sum_{i=1}^{p-1}\zeta_p^i\).
For squarefree \(N\), the Chinese remainder theorem expresses each
power of \(\zeta_N\) as a product of local powers with fixed unit
twists on the exponents. Eliminate each zero local exponent by the
prime relation. The primitive powers indexed by the units modulo
\(N\) therefore span \(\Z[\zeta_N]=\OO_{\Q(\zeta_N)}\), and
their cardinality is \(\varphi(N)\). In this permutation basis
invariance means that the integral coefficients are constant on
each orbit. Since \(\OO_{\Q(\zeta_N)}\cap K=\OO_K\), the orbit
sums \(\eta_i\) form a basis of the full maximal order.
Their sum is \((-1)^{\omega(N)}\), where \(\omega(N)\) counts
the prime factors, by the same local relations. Replacing \(\eta_0\)
by one has determinant \(\pm1\).

Number the embeddings by \(\sigma_j\eta_i=\eta_{i+j}\) and take
the further integral shear
\[
 \beta_0=1,\qquad \beta_i=\eta_i-\floor{\eta_i}\quad(1\le i<e),
 \qquad T=\sqrt N ,
\]
with floors at the identity. For every \(1\le h<e\),
\(|\tau_h|=\sqrt N\). Indeed the Chinese remainder decomposition
factors \(\tau_h\) into the prime Gauss sums for \(\chi_p^h\)
times \(e\)-th roots of unity from the twists. For a nontrivial
local character \(\psi\), expanding the squared modulus with
\(x=ty\) gives
\[
 \left|\sum_{x\ne0}\psi(x)\zeta_p^x\right|^2
   =\sum_{t\ne0}\psi(t)\sum_{y\ne0}\zeta_p^{(t-1)y}=p ,
\]
since the inner sum is \(p-1\) at \(1\) and \(-1\) elsewhere.
The same modulus holds after every conjugation.

\subsection{Valuations and limiting phases}
Write \([b]_e\) for the least nonnegative residue of \(b\).
For every \(1\le h<e\) we claim
\begin{equation}\label{eq:gauss}
 \tau_h^e=\epsilon_h\prod_{a\in U_e}
            (\rho_a\alpha)^{[h a^{-1}]_e},
 \qquad \epsilon_h\text{ a root of unity in }F .
\end{equation}
We include the prime-field calculation underlying Stickelberger's
factorization to fix the sign and inverse in the exponent.

As \((N,e)=1\), the automorphisms over \(F\) acting by
\(\zeta_N\mapsto\zeta_N^u\) multiply \(\tau_h\) by
\(\chi(u)^{-h}\). Thus \(\tau_h^e\in F\), and likewise each
local \(e\)-th power lies in \(F\). At \(\rho_a\mathfrak p_p\)
one must apply \(\rho_a^{-1}\) before reducing at \(\mathfrak p_p\).
Consequently \eqref{eq:local} reduces \(\chi_p(x)^h\) to
\(x^{-k}\), where
\[
         j=[ha^{-1}]_e\in\{1,\ldots,e-1\},\qquad
         k=(p-1)j/e\in\{1,\ldots,p-2\}.
\]
The base completion is \(\Q_p\). In the extension by
\(\zeta_p\), put \(\pi=\zeta_p-1\) and normalize \(v(\pi)=1\).
The polynomial \(((1+Z)^p-1)/Z\) is Eisenstein, so \(v(p)=p-1\).
The coefficient at \(\pi^\ell\) in the expansion of
\(\sum_{x=1}^{p-1}\chi_p(x)^h(1+\pi)^x\) reduces to
\[
                  \sum_{x=1}^{p-1}x^{-k}\binom x\ell .
\]
For \(\ell<k\) the powers lie between \(-k\) and \(-1\), hence
all sum to zero. Such a coefficient has valuation at least \(p-1\)
because it lies in the base field. Its term therefore has order
strictly greater than \(k\). At \(\ell=k\) the constant power
contributes \(-1/k!\ne0\), and all higher terms have order
greater than \(k\). This gives valuation \(k\), hence base valuation
\(ek/(p-1)=j\) for the \(e\)-th power. Other local factors are
units here by their squared modulus identities. The twists are units
and there are no other prime divisors by integrality and
\(\tau_h\overline{\tau_h}=N\).

The ideals \((\rho_a\alpha)\) use distinct primes over each \(p\)
by complete splitting. This proves equality of ideals in
\eqref{eq:gauss}. The exponents at \(a,-a\) add to \(e\), even
for \(h=e/2\) in even degree. Every embedding permutes the pairs,
so the product has modulus \(N^{e/2}\) at every embedding, as
does the left side. Their quotient is a unit whose powers lie in
a compact subset of the Minkowski lattice of \(\OO_F\). It is
therefore a root of unity, with only finitely many possibilities
for fixed \(e\).

Choose \(\theta\) so that \(z=\exp(2i\theta/e)\) is transcendental,
possible by countability. Apply Lemma~\ref{lem:sieve} with identity
direction \(\exp(i\theta)\) and all other chosen directions one.
Pass to a single subsequence on which the finitely many
\(\epsilon_h\) are constant and all \(\tau_h/\sqrt N\) converge.
The pair \(1,-1\) contributes limiting phase
\(\exp(i(2h-e)\theta)\) in \eqref{eq:gauss}. Thus
\begin{equation}\label{eq:phase}
 t_h:=\lim\frac{\tau_h}{\sqrt N}
     =\xi_h\exp(i(2h-e)\theta/e)
\end{equation}
for roots of unity \(\xi_h\). We need no independent choice of these
roots.

\subsection{Separation in every degree}
Fourier inversion in the difference \(\eta_{i+j}-\eta_i\) cancels
the constant mode. The floor changes the difference by a bounded
quantity. For \(1\le i,j<e\) it follows that
\begin{equation}\label{eq:period-limit}
 W_{ji}:=\lim\frac{\sigma_j\beta_i}{\sqrt N}
   =\frac1e\sum_{h=1}^{e-1}(\zeta^{-hj}-1)t_h\zeta^{-hi}.
\end{equation}
The matrix \((\zeta^{-hj}-1)_{j,h\ne0}\) is invertible, since a
linear combination of nonconstant characters equal to its value
at zero everywhere must vanish. The matrix \(U=(\zeta^{-hi})_{h,i\ne0}\)
is also invertible. A kernel vector would give a polynomial with
zero constant term of degree at most \(e-1\) vanishing at all
nonidentity \(e\)-th roots. Divisibility by \(1+Z+\cdots+Z^{e-1}\)
forces zero. This uses all nonidentity roots, including the
imprimitive ones. By \eqref{eq:phase} every \(t_h\ne0\), so \(W\)
is invertible and the inverse bound of Lemma~\ref{lem:special} holds.

Suppose a fixed integral quadratic relation vanishes infinitely
often on this sequence. Let \(A\) be its symmetric rational matrix
on the nonconstant coordinates. Divide the embedded equations by
\(N\) and pass to the limit. Constant and linear terms disappear,
leaving \(W_j A W_j\tp=0\) for each row. Include the tautology
at \(j=0\) with \(W_0=0\). Put \(C=UAU\tp\), with ordinary transpose
since the relation is polynomial. Substitution yields
\begin{equation}\label{eq:separate}
 \sum_{h,k=1}^{e-1} C_{hk}\xi_h\xi_k\,z^{h+k-e}
       (\zeta^{-hj}-1)(\zeta^{-kj}-1)=0
                \qquad(j\bmod e).
\end{equation}
Multiply by \(z^{e-2}\). All coefficients are algebraic, so
transcendence separates each \emph{integer} sum \(s=h+k\), even
when two sums agree modulo \(e\). For fixed \(s\) the coefficient
vector of the product of character differences is
\[
               \mathbf e_0+\mathbf e_{[s]_e}-\mathbf e_h-\mathbf e_k
\]
in the basis of characters \(j\mapsto\zeta^{-lj}\).
Frequency \(h\) is neither zero nor \([s]_e\), since \(k\ne0\bmod e\).
It occurs for no other unordered pair of this sum, as its partner
must be \(s-h\). Combining the two orders when \(h\ne k\), its
coefficient is always \(-2C_{hk}\xi_h\xi_k\). This includes
\(s=e\), where both positive terms occur at zero, and \(h=k=e/2\).
No inversion of \(h\) or \(k\) is involved. Thus \(C=0\) and
\(A=0\). The remaining constant and linear terms vanish only in
the trivial relation, by basis independence.

For comparison, setting all \(t_h=1\) in \eqref{eq:period-limit}
gives \(W_{ji}=\mathbf1_{i+j\equiv0\bmod e}\).
This matrix is invertible but every off-diagonal quadratic monomial
vanishes on each row. Invertibility alone cannot justify recovery
from these limit equations.

\begin{proof}[Conclusion of Theorem~\ref{thm:extreme}]
Lemma~\ref{lem:special} gives eventual equality on this one
sequence for each fixed \(r\), with the maximum of the thresholds
for any finite list. Together with the fixed-field argument and
\eqref{eq:bridge} and the block shear, this proves
\eqref{eq:bilinear} and the attainment statements. In degree one
the only order is \(\Z\). Setting
\(r=1\) and applying Theorem~\ref{thm:waring} proves \eqref{eq:max}.
The two numerical values follow from the known integer lengths
in ranks five and six.
\end{proof}

\section{Obstructions to rounding and representation}\label{sec:limits}

The two factors of rank in \eqref{eq:dual} cannot be reduced
uniformly by a positive power, even for the first projected vector.
We include a quantitative construction using self-dual codes.

\begin{proposition}\label{prop:code}
For every positive integer \(s\) there is an integral unimodular
lattice \(\Lambda\) of rank \(n=256s\) with \(\mu(\Lambda)>s\).
For this lattice
\[
          \mu(\Lambda)z_1>n^2/256^2,
\]
and \(\Lambda\) is not \(s\)-integrable.
\end{proposition}

\begin{proof}
Choose a prime \(64s<p<128s\) by Bertrand's postulate. Over
\(\F_p\), the sets of squares and of \(-1\) minus squares both
have size \((p+1)/2\), so \(a^2+b^2=-1\) has a solution. Set
\(m=n/2\) and let \(T_0\) be block diagonal on \(\F_p^m\) with
blocks \(\left(\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right)\).
Then \(T_0\tp T_0=-I\). The invertible change
\[
             u=x+T_0 y,\qquad v=x-T_0 y
\]
gives \(x\tp x+y\tp y=u\tp v\). For a uniformly chosen skew-symmetric
\(m\)-square matrix \(A\), the graph \(v=Au\) is totally isotropic
of dimension \(m\), hence self-dual in the original coordinates.
A fixed nonzero residue lies on it with probability at most
\(p^{1-m}\). For \(u=0\) this is immediate. For \(u\ne0\) the
map \(A\mapsto Au\) has image \(u^\perp\), since varying the
entries in a column indexed by a nonzero component of \(u\)
prescribes all the other components of \(Au\).

Every nonzero integer vector of squared length at most \(ps\)
has nonzero residue since \(ps<p^2\). Center disjoint unit cubes
up to their boundaries at the integer points of this ball. Their
union lies in the ball of radius \(\sqrt{ps}+\sqrt n/2\).
The unit ball has volume at most \((2\pi e/n)^{n/2}\), by
integrating \(\exp(-n\norm{x}^2/2)\) and bounding it below on
the ball. Since \(2\pi e<25\), the probability of a nonzero hit
is at most
\[
 p^{1-m}\left[5\left(\sqrt{ps/n}+\tfrac12\right)\right]^n
   =p\left[5\left(\tfrac1{16}+\tfrac1{2\sqrt p}\right)\right]^n
   \le p(5/8)^n<1 .
\]
Choose a graph avoiding all such hits. Its inverse image in
\(\Z^n\) has index \(p^m\) and pairings divisible by \(p\), by
polarization over \(\F_p\). Dilation by \(1/\sqrt p\) therefore
gives an integral lattice of covolume one and squared minimum
greater than \(s\). It equals its dual, proving the product bound.
An \(s\)-integral representation would give dual vectors with
\(\sum_i a_i a_i\tp=sI_n\). Each has squared length at most \(s\),
so all vanish, a contradiction.
\end{proof}

The last assertion gives the coarse bound \(\phi(s)\le256s\). The
sharper bounds of Conway and Sloane \cite{CS} were recalled in the
introduction. The product \(\mu(\Lambda)z_1\) is invariant under
scaling of the metric.

\begin{proposition}\label{prop:kernel}
Let \(x\in\Z^h\) be primitive with \(x\tp x=p\). If its integral
orthogonal kernel has a basis whose orthogonalized squared lengths
are at most \(C>1\), then \(p\le C^{h-1}\).
\end{proposition}

\begin{proof}
Adjoin to the kernel basis an integral vector pairing to one with
\(x\). This gives a basis of \(\Z^h\), and the last squared height
is \(1/p\). Thus the kernel Gram determinant is \(p\), the product
of its \(h-1\) orthogonalized squared lengths.
\end{proof}

Thus any construction that clears a growing pivot by kernel relations
of bounded length needs logarithmically many coordinates.
These two propositions alone force no logarithmic loss in
\(g_{\Z}(d)\) or in \(\phi(s)\). We next distinguish the cost of
the rounding method from an obstruction to representation itself.

\subsection{A restriction on the barrier shifts}
Let \(d\) be divisible by \(256\), let \(\gamma=1/256\), and let
\(G_0\) be the Gram of the unimodular lattice of
Proposition~\ref{prop:code} at rank \(d\). Both this lattice and
its dual have squared minimum at least \(\gamma d\).

\begin{proposition}\label{prop:budget}
On \(sG_0\), suppose an elimination satisfying \eqref{eq:minimize}
uses a fresh primitive pivot \(x_i\) of squared length \(p_i\)
in \(h_i\) rows at each step. Assume that \(S\preceq\eta I\) in
the original metric for fixed \(\eta<1\) and that, for fixed \(C\),
\begin{equation}\label{eq:cost}
     \sum_{i<d} q_{j-1}\sum_{l=1}^{h_i-1}\kappa_{il}\le C,
     \qquad j=d+1-i ,
\end{equation}
where \(\kappa_{il}\) are the orthogonalized squared lengths
of any basis of the integral kernel of \(x_i\tp\).
As \(d,s\to\infty\) these assumptions require \(s\gg d^2\log d\).
At \(s\asymp d^2\log d\) it requires \(\gg d\log d\) rows.
With at most \(c_0d\) rows for a fixed \(c_0>1\) and
\(s\asymp d^{2+\eps}\), \(\eps>0\), it requires
\(2+\eps\le(c_0-1)\eps\).
\end{proposition}

\begin{proof}
The determinant argument of Proposition~\ref{prop:kernel} gives
\(\prod_l\kappa_{il}=p_i\). Minimization in \eqref{eq:minimize}
gives \(p_i\ge(1-\eta)/z_j\).
Now \(\prod_j z_j=s^{-d}\) and \(q_{j-1}\ge z_1\ge\gamma d/s\)
for \(j\ge2\). Omitting the last pivot omits \(z_1\).
Writing \(m=\sum_{i<d}(h_i-1)\), the arithmetic-geometric mean
inequality and \eqref{eq:cost} give
\[
 \gamma d\big((1-\eta)s\big)^{d-1}
     \le (1-\eta)^{d-1}s^d z_1
     \le \prod_{i<d}p_i
     \le \left(\frac{Cs}{\gamma d m}\right)^m ,
\]
where the last expression is one if \(m=0\).
For \(A=Cs/(\gamma d)\) the maximum of \(m\log(A/m)\) is
\(A/\mathrm e\). Taking logarithms first gives \(s\gg d^2\log s\),
hence \(s\gg d^2\log d\). At \(s\asymp d^2\log d\), a subsequence
with \(m=o(d\log d)\) would have \(m\log(A/m)=o(d\log d)\),
which is impossible. With the row cap we have
\(m\le(c_0-1)d+1\). At \(s\asymp d^{2+\eps}\) this endpoint
is eventually below \(A/\mathrm e\), so substituting it and
comparing the coefficients of \(d\log d\) proves the assertion.
\end{proof}

Condition \eqref{eq:cost} is necessary when each axis is charged
using the largest available earlier dual pivot. Indeed
\eqref{eq:budget} with squared step bound \(q_{j-1}\kappa_{il}\)
requires a shift greater than \(q_{j-1}\kappa_{il}/4\) and the
total shift is bounded. At \(c_0=20\) the restriction gives
\(\eps\ge1/9\), compared with \(2/15\) in \eqref{eq:twenty}.
It does not constrain a method exploiting smaller costs in the
particular translates encountered.

\subsection{An obstruction for every integral representation}
\begin{proposition}\label{prop:volume}
For all sufficiently large \(d\) divisible by \(256\), some integral
lattice of rank \(d\) and squared minimum \(\gg d^2\log d\) has
no integral square representation. Further, for fixed \(c_0>1\),
a sufficient squared-minimum threshold \(C d^{2+\alpha}\) for
embedding in \(I_{\floor{c_0d}}\) necessarily satisfies
\[
                         \alpha\ge\frac1{2(c_0-1)}.
\]
Both obstructions hold even for even lattices and without requiring
primitive embeddings.
\end{proposition}

\begin{proof}
Use \(G_0,\gamma\) as above. Set \(D=d(d+1)/2\) and use volume
in the independent entries of symmetric matrices. For an integer
\(t>0\) define
\[
 \mathcal C=\{E:-tG_0/4\preceq E\preceq tG_0/4\}.
\]
We first show
\begin{equation}\label{eq:volume}
                  \operatorname{vol}(\mathcal C)
                \ge \tfrac12(t/(16\sqrt d))^D .
\end{equation}
Congruence by \(G_0^{1/2}\) has Jacobian
\((\det G_0)^{(d+1)/2}=1\). Indeed orthogonal congruence preserves
the trace metric and hence this volume, and diagonal congruence
multiplies the independent entries by the squares and pairwise
products of the diagonal elements.

It suffices therefore to consider \(G_0=I_d\) for this volume.
Draw the upper triangle of a symmetric matrix \(E\) independently
and uniformly in \([-1,1]\). For a unit vector \(x\), the squared
coefficients of \(x\tp Ex\) sum to \(2-\sum x_i^4\le2\).
By convexity and \(\cosh u\le\exp(u^2/2)\),
\(\mathbb E\exp(u x\tp Ex)\le\exp(u^2)\).
Using \(u=\pm2\sqrt d\) bounds the probability that
\(|x\tp Ex|>4\sqrt d\) by \(2\exp(-4d)\).
A maximal \(1/4\)-separated set on the unit sphere is a net of
size at most \(9^d\), by packing balls of radius \(1/8\).
Approximating a maximizing vector changes the quadratic value
by at most \(\norm E_{\rm op}/2\). Hence the operator norm is
at most \(8\sqrt d\) with probability at least \(1/2\) for large
\(d\). Scaling the cube by \(t/(32\sqrt d)\) gives \eqref{eq:volume}.

Average the number of integral points in translates of
\(\mathcal C\) over a fundamental domain. Some translate contains
at least \(\operatorname{vol}(\mathcal C)\) points. Subtract
one common point from all of them and add \(tG_0\).
We obtain that many distinct integral Grams with
\begin{equation}\label{eq:sandwich}
  (t/2)G_0\preceq G\preceq(3t/2)G_0,\qquad
                     \mu(G)\ge\gamma dt/2 .
\end{equation}
For even diagonals use the sublattice of index \(2^d\) and choose
\(t\) even. This costs only a factor \(2^d\) in the count.

If \(G=\sum_i a_i a_i\tp\) with \(a_i\in\Z^d\), then
\[
 \sum_i\norm{G_0^{-1/2}a_i}^2=\tr(G_0^{-1}G)\le3dt/2.
\]
The vectors are in the dual \(G_0^{-1/2}\Z^d\) of
\(G_0^{1/2}\Z^d\), of squared minimum at least \(\gamma d\).
Charge each vector the ceiling of its squared length divided by
\(\gamma d\). Each positive charge is at most twice the unrounded
value, so their sum is at most \(J=\ceil{3t/\gamma}\). Even with
no row cap we can remove zero terms and pad to \(H=J\).
With a prescribed cap pad to that \(H\). The number of possible
labeled factors is at most
\begin{equation}\label{eq:few}
                \binom{H+J}H(1+2\sqrt{J/H})^{Hd}.
\end{equation}
The binomial counts charge lists with slack. At charge \(j\)
packing balls of radius \(\sqrt{\gamma d}/2\) gives at most
\((1+2\sqrt j)^d\) choices, including one at zero. Apply concavity
and monotonicity of \(\log(1+2\sqrt x)\) to each list.
Each factor determines just one labeled Gram.

Use natural logarithms and round \(t\) up to the next even integer.
At \(t=\delta d\log d+O(1)\), \(H=J\), the logarithm of the lower
count divided by \(d^2\log d\) tends to \(1/4\), even with the
index loss. The corresponding upper limit from \eqref{eq:few} is
at most \(3\delta\log(3)/\gamma\), since the binomial costs
\(O(J)\) in the logarithm. Take \(\delta=\gamma/100\).

For \(H=\floor{c_0d}\) and \(t=C' d^{1+\alpha}+O(1)\),
\(\alpha\ge0\), the respective coefficients are
\(1/4+\alpha/2\) and at most \(c_0\alpha/2\). Indeed the
logarithm of the binomial is \(O(d\log d)\) for fixed parameters.
The lower coefficient is larger when
\(\alpha<1/(2(c_0-1))\). Taking \(C'\) arbitrarily large in
\eqref{eq:sandwich} rules out every proposed constant \(C\).
Negative \(\alpha\) are excluded already by the first assertion.
\end{proof}

The matrices in \eqref{eq:sandwich} need not be divisible entrywise
by \(t\). These large-minimum examples therefore give no upper bound
on the Conway--Sloane function \(\phi(t)\). The estimates
\(g_{\Z}(d)=O(d^2)\), \(\phi(s)\gg\sqrt s\), and a cubic
squared-minimum threshold for primitive embeddings in linear
dimension remain open here.

\section{Compression over orders}\label{sec:orders}

We record the module version of the upper bound from \cite{Chen}.
The conclusion preserves all ordered pairings, including mixed terms.

\begin{proposition}[Compression of pairings]\label{prop:pairings}
Let \(R\) be a ring with involution \(*\) whose additive group is free
of rank \(e\ge1\), for instance an order in a number field or in a
quaternion algebra. Let \(X\) be a finitely generated right \(R\)-module,
torsion-free over \(\Z\), with \(X_{\Q}\simeq R_{\Q}^d\) as right
modules after extension to \(\Q\). For any finite family
\(f_i\in\Hom_R(X,R)\) there are \(h\le W(ed)\) forms \(g_j\) in
their additive span such that
\begin{equation}\label{eq:pair}
 \sum_i f_i(x)^* f_i(y)=\sum_{j=1}^h g_j(x)^*g_j(y)
                   \qquad(x,y\in X).
\end{equation}
The bound can be replaced by \(W(n)\) for the additive rank \(n\)
of that span. In particular, for every totally real order \(\OO\)
of degree \(e\), its Pythagoras number satisfies
\(P(\OO)\le4096e^2L_e\).
\end{proposition}

For a commutative order the transfer to integer coefficients
is due to earlier work. Kala and Yatsyna
\cite[Proposition 3.1 and Corollary 3.3]{KY18} gave a degree-only
Pythagoras bound. Kr\'asensk\'y and Yatsyna
\cite[Theorems 1.1, 1.2 and 4.1]{KrY} proved in particular
\(g_{\OO}(d)\le g_{\Z}(ed)\) and discussed related transfers.
Substituting the integer bound proves the corresponding numerical
estimate. For class-number-one totally real fields, Chan and
Icaza \cite{CI} gave a field-dependent bound exponential in
\(\sqrt d\). In the Hermitian setting \cite{BCIL} gives such a
bound over class-number-one imaginary quadratic fields.
Liu \cite{Liu} gives explicit bounds in every rank for representable
Hermitian lattices over the maximal orders of all imaginary
quadratic fields. Our argument uses only the additive rank of the
module of forms and preserves the order of multiplication.

\begin{proof}[Proof of Proposition~\ref{prop:pairings}]
Write \(F=\Hom_R(X,R)\). Evaluation on finitely many generators
identifies \(F\) with a subgroup of a finite power of the free
abelian group \(R\). Extension to \(\Q\) identifies \(F_\Q\)
with \(\Hom_{R_\Q}(X_\Q,R_\Q)\), since one can clear denominators
on the generators of \(X\). In particular \(F\) has additive
rank \(ed\). Choose a \(\Z\)-basis \(f^{(1)},\ldots,f^{(n)}\)
of the subgroup generated by the input forms and write
\(f_i=\sum_a C_{ia}f^{(a)}\). Theorem~\ref{thm:waring} gives
\(B\tp B=C\tp C\) with at most \(W(n)\) rows in \(B\).
Set \(g_j=\sum_a B_{ja}f^{(a)}\). Expansion gives
\[
  \sum_i f_i(x)^*f_i(y)=
    \sum_{a,b}(C\tp C)_{ab}f^{(a)}(x)^*f^{(b)}(y).
\]
The same expression results from \(B\). Integer scalars are central,
so this proves \eqref{eq:pair} without interchanging the factors.
For a totally real order use \(X=R=\OO\), the identity involution
and \(x=y=1\).
\end{proof}

This includes nonfree projective modules and, for free modules, the
coefficient identity \(B^*B=A^*A\). The additive ranks for imaginary
quadratic and rational quaternion orders are two and four, respectively.
For a CM field one uses the absolute degree. The proof also compresses
ordinary scalar squares in any unital ring free of finite additive
rank \(e\), by expanding the two factors of each square in the same
integral basis.

\section{A positive integral lift of a Hermitian pairing}\label{sec:herm}

We prove Theorem~\ref{thm:lift}(i). Use the notation of the
introduction and put \(m_0=rD\), so \(K=\max(2T,2nm_0)\).
There are two issues. First we need an additive lattice on which
the integral functionals correspond exactly to \(R\)-linear forms.
Then a signed representation gives an integral point in a fiber
of a projection, and we must find a positive point in the same
fiber without losing integrality.

\subsection{Trace and the diagonal condition}
The form \(B\) is the sum of the Euclidean scalar products at the
infinite places. Its double is integral on \(R\). Indeed \(2\tau\)
is twice the field trace in the totally real case, the field trace
in the CM case, and the absolute trace of the reduced trace in the
quaternion case. Elements of an order are integral by their matrices
of multiplication. In the quaternion case the two eigenvalues in
a splitting representation are integral, since they satisfy the
same monic polynomial, so their sum is integral in the center.
It follows that \(D\) is a positive integer. In the CM case it
is the absolute value of the discriminant of the order, since conjugation acts
unimodularly. If \(B_R=(B(b_i,b_j))\), then
\[
                      B_R^{-1}=2\operatorname{adj}(2B_R)/D .
\]
The argument works with any positive integer clearing the
denominators of \(B_R^{-1}\) in place of \(D\), provided it is
used throughout \(m_0,K\) and \eqref{eq:hermitian}.

Condition \eqref{eq:diag} is necessary. It suffices to test it on
a set of right module generators. Indeed \(\NN_R\) is closed
under \(b\mapsto a^*ba\) for \(a\in R\), and a pair of cross
terms in an expansion has the form
\begin{equation}\label{eq:cross}
                 c+c^*=(1+c)^*(1+c)-1-c^*c,\qquad c\in R .
\end{equation}
In particular the condition is automatic for even \(s\). It is
automatic for all \(s\) over imaginary quadratic orders and definite
quaternion orders over \(\Q\), where the integral fixed scalars
are \(\Z\). For totally real orders the condition is that each
\(sh(x,x)\) be a square modulo \(2R\). Indeed \(2R\subseteq\NN_R\)
by \eqref{eq:cross}, and the squares modulo \(2R\) form an additive
subgroup.

Full pairing integrality is essential here. Over \(\Z[i]\) the
matrix
\[
                 \begin{pmatrix}N&i/2\\-i/2&N\end{pmatrix},
                    \qquad N\in\Z_{\ge1},
\]
has integral values on the diagonal of the pairing, since the
mixed term on \((x,y)\) is \(-\operatorname{Im}(\bar x y)\).
Its minimum is at least \(N-1/2\), but an odd multiplier leaves
a nonintegral off-diagonal entry.

\subsection{The additive lattice and the trace projection}
Let \(V=X_\R\) and \(F=\Hom_R(X,R)\). Identify \(f\in F\)
with the real functional \(\ell_f(x)=\tau(f(x))\) on \(V\).
After extension to \(\R\) this is an isomorphism \(F_\R\to V^\vee\).
In fact testing \(xa\) for all \(a\in A_\R\) recovers \(f(x)\)
by nondegeneracy of \(\tau(ba)\) in \(b\), and the two dimensions
are \(n\). Set
\[
             \Gamma=\{x\in V:\ell_f(x)\in\Z\text{ for every }f\in F\}.
\]
The integral functionals on \(\Gamma\) are precisely the \(\ell_f\),
by lattice biduality. Cyclicity of the real part gives
\(\ell_f(xb)=\ell_{bf}(x)\) for \(b\in R\), so \(\Gamma R\subseteq\Gamma\).
For \(x\in\Gamma\) one also has \(B(b_i,f(x))\in\Z\), by testing
\(b_i^*f\). Thus \(Df(x)\in R\).

Projectivity provides a finite dual basis, namely \(x_j\in X\) and
\(f_j\in F\) with \(x=\sum_j x_j f_j(x)\). Take the images of
the standard basis and the coordinate functions of a splitting
of a finite free surjection to obtain these data. The formula
extends to \(V\), whence
\begin{equation}\label{eq:gamma}
                              D\Gamma\subseteq X.
\end{equation}

For a real symmetric bilinear form \(S\) on \(V\), define
\begin{equation}\label{eq:Q}
     Q(S)(x,y)=\frac1r\sum_{i=1}^e S(xb_i,yb_i^\vee),\qquad
                  B(b_i,b_j^\vee)=\delta_{ij}.
\end{equation}
Write \(\Sym_{\Z}(\Gamma)\) for the symmetric bilinear forms
integral on \(\Gamma\).

\begin{lemma}\label{lem:Q}
The map \(Q\) is a positive projection, fixes every Hermitian
trace form, and satisfies
\[
     m_0 Q(\Sym_{\Z}(\Gamma))\subseteq\Sym_{\Z}(\Gamma).
\]
Writing \(\ell^2(x,y)=\ell(x)\ell(y)\), one has
\begin{equation}\label{eq:rankone}
           rQ(\ell_f^2)(x,y)=\tau(f(x)^*f(y)).
\end{equation}
\end{lemma}

\begin{proof}
The tensor in \eqref{eq:Q} is independent of basis by the inverse
transpose rule. Evaluate it in a real orthonormal basis supported
one place at a time. All mixed-place terms disappear. In each
place the formula averages the pullbacks by right multiplication
by \(1\), by \(1,i\), or by \(1,i,j,k\), as applicable. Products
permute the respective list up to signs, and signs act trivially
on bilinear forms. Thus \(Q^2=Q\), and the formula preserves
positive semidefiniteness. A Hermitian trace form is fixed since
\(\Rea(u^*au)=\Rea(a)\) for the listed units \(u\).
The coordinates \(\Rea(au)\) for these units are the real
coordinates of \(a\) up to signs. Taking their scalar product for
\(a=f(x),f(y)\) proves \eqref{eq:rankone}.
Finally use the original integral basis in \eqref{eq:Q}. Since
\(Db_i^\vee\in R\) and \(\Gamma R\subseteq\Gamma\), multiplication
by \(rD\) gives the stated integrality.
\end{proof}

\begin{example}\label{ex:ideal}
The distinction between \(X\) and \(\Gamma\) occurs already for an
ideal. Put \(\omega=\sqrt{-5}\), \(R=\Z[\omega]\), and
\(X=(2,1+\omega)\). This ideal has index two and is nonprincipal,
since \(a^2+5b^2=2\) has no integral solution. A dual basis identity is
\[
               2(-1)+(1+\omega)(1-\omega)/2=1 .
\]
Indeed the two multipliers send \(X\) into \(R\). Every map in
\(F\) is multiplication by a field element, by rational extension.
Testing the two generators gives
\(F=\Z+\Z(1+\omega)/2\). Consequently
\[
           \Gamma=\Z(1+\omega/5)+\Z(-2\omega/5),\qquad
           [\Gamma:X]=5 .
\]
For instance \(x\mapsto\Rea((\omega/5)x)\) takes integral values on
\(X\), but multiplication by \(\omega/5\) does not send \(2\) to
\(R\). Passing to \(\Gamma\) excludes this functional.
\end{example}

\subsection{Making a signed lift positive}
Let \(P=(s/r)\tau h\), a positive definite real form on \(V\)
with \(Q(P)=P\). Pull \(sh\) back along a split surjection
\(R^N\to X\). By \eqref{eq:diag} each diagonal entry is a signed
sum of \(a^*a\). For the off-diagonal pair with entry \(c\in R\)
in position \((i,j)\), take the Hermitian square of the form
\(u_i+cu_j\) on free coordinates and subtract the squares of
\(u_i\) and \(cu_j\). This leaves exactly the entries \(c,c^*\).
Restriction along the splitting writes \(sh\) as a signed sum
of Hermitian squares on \(X\). Replacing these by the corresponding
signed \(\ell_f^2\) gives, by \eqref{eq:rankone},
\[
                      E\in\Sym_{\Z}(\Gamma),\qquad Q(E)=P.
\]
The form \(E\) need not be positive.

\begin{lemma}\label{lem:positive}
Under \eqref{eq:hermitian} there exists \(A'\in\Sym_{\Z}(\Gamma)\)
with
\[
             Q(A')=P,\qquad \tfrac12P\preceq A'\preceq\tfrac32P .
\]
The lattice \((\Gamma,A')\) satisfies the projected dual condition
of Theorem~\ref{thm:embed} at rank \(n\).
\end{lemma}

\begin{proof}
In the metric \(P\), \eqref{eq:gamma} gives
\[
          \mu_P(\Gamma)\ge s\mu_\tau(h)/(rD^2).
\]
For any independent \(x_1,\ldots,x_\ell\in\Gamma\) the matrix of
\(2\tau h\) on the \(Dx_i\) is integral positive definite. Hence
every rank-\(\ell\) sublattice has Gram determinant in \(P\) at
least \((s/(2rD^2))^\ell\). The alternatives in \eqref{eq:hermitian}
give respectively a minimum at least \(n^2K\) or determinants at
least \((nK)^\ell\). By \eqref{eq:dual} the largest squared pivot
\(q\) of a projected shortest dual basis in this metric is at most
\(1/K\).

Regard the dual vectors \(y_i\) as functionals on \(\Gamma\).
In lexicographic order on pairs \(i\le j\), take the basis
\[
       y_i\otimes y_i,\qquad y_i\otimes y_j+y_j\otimes y_i\quad(i<j)
\]
of \(\Sym_{\Z}(\Gamma)\). Here the tensors denote bilinear forms.
In the Frobenius metric induced by \(P\) the orthogonalizations
are the same expressions with hats on the \(y_i\). Indeed, expanding
each tensor and sorting the indices gives only earlier pairs
besides the leading one, and the resulting hatted tensors are
orthogonal. Their squared lengths sum to
\(\sum_i z_i^2+2\sum_{i<j}z_i z_j=(\sum_i z_i)^2\le n^2q^2\).

Round \(P-E\) in reverse order in this basis multiplied by \(m_0\),
subtracting the nearest integral multiple at each step. Each
remaining orthogonal coefficient has absolute value at most
\(1/2\). Adding the subtracted form to \(E\) gives
\[
        S\in E+m_0\Sym_{\Z}(\Gamma),\qquad
        \norm{S-P}_{F,P}\le m_0nq/2\le1/4 .
\]
Set
\[
         A'=E+(I-Q)(S-E)=P+(I-Q)(S-P).
\]
The first expression and Lemma~\ref{lem:Q} give integrality
and \(Q(A')=P\). In the second expression the Frobenius bound
gives \(-P/4\preceq S-P\preceq P/4\). Positivity of \(Q\)
gives the same inequalities for \(Q(S-P)\), proving the claim
on \(A'\).

In particular the minimum is at least \(n^2K/2\) in the first
case. In the second, determinants on rank-\(\ell\) sublattices
are at least \((nK/2)^\ell\), by restricting \(A'\succeq P/2\)
and comparing eigenvalues in the restricted \(P\)-metric. A
fresh projected shortest basis for \(A'\) therefore has squared
pivots at most \(2/K\le1/T\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:lift}\textup{(i)}]
Apply Theorem~\ref{thm:embed} to the form in
Lemma~\ref{lem:positive} to obtain \(A'=\sum_{i=1}^H\ell_{g_i}^2\) with \(g_i\in F\). By
\eqref{eq:rankone},
\[
           \sum_i\tau(g_i(x)^*g_i(y))=rP(x,y)=s\tau(h(x,y)).
\]
Replacing \(y\) by \(ya\) and varying \(a\) after real extension
recovers the full Hermitian pairing by nondegeneracy of the trace.

The primitive integral embedding of \(\Gamma\) has an additive
left inverse. Dualizing shows that the \(\ell_{g_i}\) generate its
whole additive dual, so the \(g_i\) generate \(F\) over \(\Z\).
For the projective dual basis write \(f_j=\sum_i c_{ji}g_i\)
with \(c_{ji}\in\Z\). The map
\[
             (a_i)\longmapsto\sum_i\left(\sum_j x_j c_{ji}\right)a_i
\]
is right \(R\)-linear and takes \((g_i(x))\) to \(x\).
\end{proof}

\subsection{Consequences}
For a fixed maximal imaginary quadratic order \(R\), let
\(\phi_R^*(s)\) be the first rank of a positive definite integral
Hermitian lattice for which \(sh\) has no representation by a
sum of Hermitian linear squares. The underlying modules are
finitely generated and torsion-free over \(R\). Set the first
rank equal to infinity if no rank fails. Then
\begin{equation}\label{eq:hermphi}
               \phi_R^*(s)\gg_R \sqrt{s/\log(2s)} .
\end{equation}
Indeed these modules are projective because \(R\) is Dedekind.
In the small-threshold case \(K\le\max(8192,2rD)nL_n\), so
\(s\ge 2rD^2e^2\max(8192,2rD)d^2 L_{ed}\) suffices.
For a failing rank \(d\le s\), use
\(L_{ed}\le L_s+\ceil{\log_2 e}\). Larger ranks satisfy the
bound immediately. The same proof gives \eqref{eq:hermphi} for
projective modules of rational rank \(d\) over any fixed
conjugation-stable definite quaternion order over \(\Q\).

For a totally real order take \(X=R\) and \(h(x,y)=x\alpha y\)
with \(\alpha\in R\) totally positive. For every even \(s\)
satisfying the second bound of \eqref{eq:hermitian} this gives
\(s\alpha\) as a sum of at most \(5(t+2)e\) squares in linear
dimension. Compare the five-square result with field-dependent
size and local conditions in \cite[Theorem 5 and Corollary 2]{KY20}.
For odd \(s\), the totally positive element \(2+\sqrt2\) of
\(\Z[\sqrt2]\) fails \eqref{eq:diag}, since every square has
even coefficient of \(\sqrt2\).

\section{Orthogonal sums of a fixed lattice}\label{sec:target}

We prove Theorem~\ref{thm:lift}(ii). Recall that the target \(L\)
has scale one, rank \(u\), determinant \(\Delta\), and minimum
\(a\). The gcd of its norms divides two by polarization.
For an even target the parity requirement is necessary even for
rank-one sources of arbitrarily large odd norm. For a target of
scale \(b>1\), divisibility of every source pairing by \(b\) is
necessary. One can then divide both Grams by \(b\), recompute
the parameters and test parity on the divided lattices.

\subsection{Matching the Gram modulo the minimum}
Write \(G\) for the source Gram in the primal basis associated
with the dual flag. We first construct a map
\(C_0:\Lambda\to L^{\perp 10d}\) with
\begin{equation}\label{eq:congruence}
                        \Gram(C_0)\equiv G\pmod a .
\end{equation}
Here \(\Gram(C)\) denotes the Gram on the source basis of the
images under \(C\). For \(a=1\) take zero. Otherwise choose
\(v,w\in L\) with \(\la v,w\ra\equiv1\pmod a\). Indeed for each
prime power \(p^k\Vert a\) some pairing is a unit modulo \(p^k\),
by scale one. Multiply the second vector by the inverse of this
pairing modulo \(p^k\), and combine both sets of coordinates by
the Chinese remainder theorem. No one entry of a given basis
Gram need be a unit modulo \(a\).

When \(L\) is odd, use up to \(d\) separate copies, sending the
basis vector at each odd diagonal position to a fixed odd-norm
vector and the other basis vectors to zero. Subtract these Grams.
The remaining matrix has even diagonal, also when \(L\) is even
by hypothesis. Write it as \(F+F\tp\) over \(\Z\), taking \(F\)
upper triangular with half the diagonal entries. Let \(f_i\)
be row \(i\) of \(F\), and \(e_i\) the \(i\)-th coordinate
functional. The map \(v e_i+w f_i\) contributes
\[
 \norm{v}^2 e_i\tp e_i+\norm{w}^2 f_i\tp f_i+
                    \la v,w\ra(e_i\tp f_i+f_i\tp e_i).
\]
Write \(a-1=\sum_{j=1}^4 n_j^2\). Use eight further copies for
the separate maps \(n_j v e_i\) and \(n_j w f_i\).
The two pure contributions now have coefficients divisible by
\(a\). Summing the mixed contributions over \(i\) gives \(F+F\tp\)
modulo \(a\). This proves \eqref{eq:congruence} in at most
\(d+9d\) copies.

\subsection{A small representative of the congruence class}
Take a basis of \(L\) by successive shortest projections. Each
squared pivot is at most \(u\Delta\). In fact the remaining
projected Gram determinant is \(\Delta\) divided by the positive
integral determinant of the prefix, so \eqref{eq:cube} gives
this bound. Concatenate the bases of the copies. In the source,
\eqref{eq:repeated} and \eqref{eq:dual} give \(q_d\le1/T_L\).

Consider the affine lattice of maps
\[
               C_0+a\bigl(L^{\perp 10d}\otimes\Lambda^*\bigr).
\]
All these maps satisfy \eqref{eq:congruence}. Their change
tensors have orthogonalized squared lengths bounded by
\[
              a^2u\Delta q_d\le1/M',\qquad M'=256ud .
\]
Apply Lemmas~\ref{lem:row} and \ref{lem:barrier} to the whole map,
using every dual index at each output axis. Start at \(\lambda=1/4\)
with \(S=0\), \(C=4d\) in \eqref{eq:budget}, shift \(4/M'\)
and \(\eta=1/M'\). The required inequality is
\((4d+M'/4)/(4M')<1\). There are \(10ud\) axes, so the resulting
map \(C_1\) satisfies
\[
         C_1^* C_1\prec\left(\tfrac14+40ud/M'\right)I
                     =\tfrac{13}{32}I\prec\tfrac12 I .
\]
This bound is independent of the size of \(C_0\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:lift}\textup{(ii)}]
The integral Gram
\[
                  G'=\frac{G-\Gram(C_1)}{a}\succ\frac{G}{2a}
\]
has minimum at least \(d^2T\) in the first case of
\eqref{eq:repeated}. In the second case each rank-\(\ell\)
sublattice has determinant in \(G'\) at least
\((s/(2a))^\ell\ge(dT)^\ell\). This uses only determinant
comparison and does not require \(a\mid s\). Thus \eqref{eq:dual}
and Theorem~\ref{thm:embed} give a primitive factor of \(G'\)
in \(I_H\).

Send each of its integer coordinates to a separate new copy of
\(L\) along a shortest vector \(v_0\). Together with \(C_1\)
this gives Gram \(G\). The vector \(v_0\) is primitive, so there
is an integral functional taking value one on it. Apply this
functional on the new copies and follow by the left inverse
for the factor of \(G'\). This gives an integral retraction.
\end{proof}

By \eqref{eq:cube}, \(a\le u\Delta^{1/u}\le u\Delta\), so one
may use \(\max(256u^4\Delta^3d,2u\Delta T)\) in place of \(T_L\)
uniformly over the genus. In the linear choice the number of
copies is \(10d+5(t+2)d\).

\begin{example}\label{ex:six}
Consider the two target Grams and their respective source Grams
\[
 \begin{array}{c@{\qquad}c}
  \begin{pmatrix}6&3\\3&8\end{pmatrix} &
     5750791\begin{pmatrix}4&1\\1&10\end{pmatrix}\\[6pt]
  \begin{pmatrix}6&2\\2&9\end{pmatrix} &
     7372807\begin{pmatrix}3&1\\1&10\end{pmatrix}.
 \end{array}
\]
Both targets have scale one and minimum six. Completing the square
in the first variable leaves a coefficient \(\Delta/6>6\) on
the second square, where \(\Delta=39,50\), respectively.
No Gram entry is invertible modulo six. The first target and
its source are even. Both multipliers are one modulo six and
satisfy \(s\ge2T_L\) for the small threshold. In the accompanying
computation the initial congruence maps have second squared length
larger than the prescribed one. After rounding the \(40\) output
axes of \(20\) copies, the residual Grams use \(19\) and \(26\)
integer coordinates, respectively, in this construction.
\end{example}

\subsection{Even sources and universality}
Every even source satisfying the dual condition of
Theorem~\ref{thm:embed} embeds primitively into
\[
                D_H=\{x\in\Z^H:\textstyle\sum_i x_i\equiv0\pmod2\}.
\]
Indeed the parity of the sum of the coordinates is that of the
squared length, and the retraction restricts to \(D_H\).
For \(L=E_8\) take \(u=8,\Delta=1,a=2\). The roots
\(e_1-e_2,e_2-e_3\) in \(D_8\subset E_8\) have pairing \(-1\).
Their pure contributions vanish modulo two, so the congruence
construction needs only \(d\) copies. The smaller number of
axes preserves the barrier estimate, giving \(H+d\) copies
under \eqref{eq:repeated}.

A single lattice representing all integral lattices of rank \(d\)
cannot have polynomial rank in \(d\). Indeed Park, Visser, Yatsyna
and Yoon \cite[Theorem 1.1]{PVYY} give for the least such rank
\[
              \log U_{\Z}(d)=(1/4+o(1))d^2\log d .
\]
Nor can a threshold depending only on the source rank ensure
representation by an arbitrary unimodular target of unbounded rank.
By Proposition~\ref{prop:code} the minimum of a unimodular target can
exceed any prescribed norm, so such a target represents no rank-one
source of smaller norm.

\section{Unique sums of higher even powers}\label{sec:powers}

We prove Theorem~\ref{thm:higher}. For pairs of integers \((a,b)\)
in a decomposition, the coefficient of \(X^{m-k}Y^k\) divided by
\(\binom mk\) is \(\sum a^{m-k}b^k\). Equality of the forms therefore
gives equality of the sums of any homogeneous polynomial of degree
\(m\) on the coefficient pairs. We will use this fact with the
two real embeddings of a quadratic order.

\subsection{Forcing an extreme summand}
First take an integer \(t\ge4\), put \(D=t^2-1\), and write
\(\eps=t+\sqrt D\). Encode a linear form \(aX+bY\) by
\(\gamma=a+b\sqrt D\). Multiplication by \(\eps\) on pairs
has determinant one, so simultaneous multiplication by any
power of \(\eps\) is an integral unimodular change of variables
by transpose. The inverse unit is \(t-\sqrt D\).

Suppose the sum for a nonempty finite set \(J\) of exponents
has another representation with nonzero rows. Multiply both
families of pairs by \(\eps^{-\max J}\). For a transformed
competing pair \((A,B)\) put \(x=A+B\sqrt D,\ y=A-B\sqrt D\).
Write \(K=\{\max J-j:j\in J\}\), a subset of the nonnegative
integers containing zero. Comparing moments gives
\begin{equation}\label{eq:pure}
     1\le\sum x^m=\sum_{k\in K}\eps^{-mk}<2,\qquad
     \sum x^{m-2}y^2=\sum_{k\in K}\eps^{-(m-4)k}.
\end{equation}
For \(m\ge6\) the second sum is less than two, since \(\eps>7\).
For \(m=4\) it equals \(|J|\). All summands are nonnegative and
\(|x|<2\). If each \(B\ne0\), then
\(|y|\ge2\sqrt D-|x|>2(\sqrt D-1)\), giving
\begin{equation}\label{eq:forced}
                \sum x^m\le
                (\sqrt D-1)^{-2}\sum x^{m-2}y^2 .
\end{equation}
For \(m\ge6\) and \(t=4\) the right side of \eqref{eq:forced}
is less than one.
The same holds for all even \(m\ge4\) if \(|J|\le N\) and
\(t=N+3\), since \(\sqrt D>t-1\).

Hence some \(B=0\), and the nonzero integer \(A\) must be \(\pm1\)
by \eqref{eq:pure}. Undo the change, remove the common extreme
summand, and continue with the \emph{same} \(t\). Only zero rows
can represent zero by even powers. This proves the fixed-unit
claim for \(m\ge6\), and also proves uniqueness for the family
of \(N\) consecutive powers starting at zero with \(t=N+3\)
in every even degree at least four. To obtain the full height
bound for quartics we need \(t\) independent of \(N\).

\subsection{The quartic case with a fixed unit}
Take \(D=15\), \(\eps=4+\sqrt{15}\), and write a prime for
conjugation. Cancel common powers up to sign from any proposed
quartic identity. Denote the remaining exponent set by \(J\)
and the remaining competing elements by
\(\gamma_i\in\Z[\sqrt{15}]\setminus\{0\}\). The pure and middle
moments give
\begin{equation}\label{eq:quartic}
 \sum_{j\in J}\eps^{4j}=\sum_i\gamma_i^4,\qquad
 \kappa:=|J|=\sum_i w_i,\qquad w_i=(\gamma_i\gamma_i')^2\in\Z_{\ge1}.
\end{equation}
The pure moment alone permits the identity
\(1+\eps^8=3842\eps^4\), since \(\eps^4+\eps^{-4}=3842\).
The corresponding middle moments are \(2\) and \(3842\).

Suppose \(\kappa>0\). For each \(i\) choose \(q_i\in\Z\) so that
\(\beta_i=\eps^{-q_i}\gamma_i\) satisfies
\[
               \eps^{-1}\le|\beta_i/\beta_i'|<\eps .
\]
A step in \(q_i\) multiplies this ratio by \(\eps^{-2}\).
It follows that
\begin{equation}\label{eq:balance}
              \beta_i^4,\;(\beta_i')^4\le\eps^2 w_i .
\end{equation}
When \(w_i=1\), both absolute values are at most
\(\sqrt\eps<\sqrt{15}\). The difference
\(\beta_i-\beta_i'\) is an integral multiple of \(2\sqrt{15}\),
so it vanishes and \(\beta_i=\pm1\).
Consequently \(q_i\notin J\) for such a row by cancellation.
Every other row costs at least four in the second sum of
\eqref{eq:quartic}. At most \(\kappa/4\) positions of \(J\) can
therefore equal any \(q_i\).

Let \(U\) be the set of the remaining positions. For \(j\in U\)
split the first identity of \eqref{eq:quartic} at \(j\) and divide
by \(\eps^{4j}\). We obtain the two expressions
\begin{align*}
 R_j&=\sum_{\substack{k\in J\\ k\le j}}\eps^{4(k-j)}
             -\sum_{q_i<j}\eps^{4(q_i-j)}\beta_i^4\\
    &=\sum_{q_i>j}\eps^{4(q_i-j)}\beta_i^4
             -\sum_{\substack{k\in J\\ k>j}}\eps^{4(k-j)} .
\end{align*}
Since \(\eps\) is a unit, \(R_j\in\Z[\sqrt{15}]\). Define
\[
                       E_j=\sum_i\eps^{2-4|q_i-j|}w_i .
\]
Use the first expression for \(R_j\) and the conjugate of the
second for \(R_j'\). By \eqref{eq:balance} and the geometric
series,
\[
   1-E_j\le R_j\le\frac1{1-\eps^{-4}},\qquad
   |R_j'|\le E_j+\frac{\eps^{-4}}{1-\eps^{-4}} .
\]
If \(E_j<1/4\), then \(0<R_j<4/3\) and \(|R_j'|<1/3\).
This is impossible since \(R_jR_j'\) is a nonzero integer.
Thus \(E_j\ge1/4\) for every \(j\in U\). For each \(i\) the
distances \(|q_i-j|\) are positive, with at most two occurrences
of each value. We conclude that
\[
  |U|\le4\sum_{j\in U}E_j
       \le8\kappa\sum_{h\ge1}\eps^{2-4h}
       =\frac{8\eps^{-2}}{1-\eps^{-4}}\kappa< \kappa/4 ,
\]
where the last step uses \(\eps>7\). But \(|U|\ge3\kappa/4\).
This contradiction proves that every row canceled. It proves
uniqueness even for nonconsecutive exponents of either sign.

\subsection{The height of the shortest representations}
We finish the proof of Theorem~\ref{thm:higher}. A bound \(H\)
on the pure coefficients limits the coordinates of every summand
and bounds the number of nonzero rows by \(dH\), since each row
contributes at least one to the sum of the pure coefficients.
Thus the maxima defining the length functions exist.

For the lower bound use \(J=\{0,\ldots,N-1\}\) and the fixed unit.
Since \(|a_j|,|b_j|\le\eps^j\) for \(j\ge0\), every coefficient
is at most
\[
          2^m\sum_{j=0}^{N-1}\eps^{mj}
                       \le 2^{m+1}\eps^{m(N-1)}
\]
in absolute value. For \(H\ge2^{m+1}\) take
\[
           N=1+\floor{\frac{\log(H/2^{m+1})}{m\log\eps}} .
\]
The binary length is \(N\). Setting any additional variables to
zero shows that the length in \(d\) variables is still \(N\).
The monomial \(X_1^m\) handles bounded heights. This proves the
lower bound even with all coefficients bounded.

For the upper bound we use the subset argument for integer cones
\cite{ES,Shmonin}. Among all expressions
\(\sum_{i=1}^k c_i L_i^m\) with distinct nonzero powers and
positive integral weights choose one of least support \(k\).
All \(2^k\) unweighted subset sums of these powers are distinct.
Indeed canceling a common part from a collision leaves disjoint
nonempty sides, since a nonempty sum cannot vanish. Subtract
the least weight on the first side from all weights on that side
and add it to all weights on the second. This preserves the form
and decreases the support.

Write \(a_i\) for the coefficient vector of \(L_i\). For each
multi-index \(\alpha\) of weight \(m\), divide the coefficient
of \(X^\alpha\) by its multinomial factor. The resulting integer
for a subset \(I\) satisfies, by the weighted arithmetic-geometric
mean inequality,
\[
 \left|\sum_{i\in I} a_i^\alpha\right|
   \le\sum_{j:\alpha_j>0}\frac{\alpha_j}{m}
                        \sum_{i\in I}|a_{ij}|^m\le H.
\]
Here each pure subset sum is bounded by the corresponding original
pure coefficient, since \(c_i\ge1\) and \(m\) is even. The box
therefore contains at most \((2H+1)^{\binom{d+m-1}{m}}\) such
vectors. Comparing with \(2^k\) bounds \(k\).
By the Hilbert--Waring theorem \cite{Hilbert}, each \(c_i\) is
a sum of at most \(g(m)\) integral \(m\)-th powers. Absorb the
scalars in \(L_i\). This proves \eqref{eq:height}.

In one homogeneous variable the same scalar theorem gives bounded
length. For the binary family set \(X=1\) instead. In any expression
of the resulting polynomial as a sum of \(m\)-th powers in
\(\Z[Y]\), the leading coefficients of the terms of largest degree
cannot cancel. Every competing polynomial has degree at most one
and homogenization recovers a binary decomposition. Thus even
degree at most \(m\) suffices for unbounded length in \(\Z[Y]\).

\section{Seven and eight variables}\label{sec:small}

\begin{mainthm}[Small ranks]\label{thm:small}
For the representable class,
\[
             11\le g_{\Z}(7)\le14,\qquad 13\le g_{\Z}(8)\le32 .
\]
\end{mainthm}

The exact values remain \textbf{open}. The possibilities left here
are \(11,12,13,14\) and \(13,\ldots,32\), respectively. The lower
endpoints are classical. We first record why they occur. Then we
prove the upper bounds separately. Only the seven-variable argument
requires an exhaustive search.

\subsection{The lower endpoints and shortening}
Put
\[
 A_2'=\begin{pmatrix}2&1\\1&2\end{pmatrix},\qquad
 K_2=\begin{pmatrix}2&1\\1&3\end{pmatrix}.
\]
The examples \((A_2')^{\perp3}\perp[2]\) and
\((A_2')^{\perp3}\perp K_2\) have lengths eleven and thirteen,
by the block argument of Kim and Oh \cite[Theorem 3]{KO96}.
Indeed for \(A_2'\) use rows \((1,0),(1,1),(0,1)\), and for \(K_2\)
append another \((0,1)\). Two columns of squared norm two and pairing
one occupy exactly three coordinates. On these coordinates every
integral vector orthogonal to both is a multiple of a vector with
three entries of absolute value one. Hence any further orthogonal
column of squared norm two vanishes there. The three pairs require
nine disjoint positions, and the last norm-two column requires two
more. In the second example the norm-three column must meet this
last pair of positions and hence vanishes on all earlier triples.
After changing signs its entries on the pair sum to one. With
squared norm at most three they cost exactly one. The remaining two
units require two new positions.

Every sublist of the rows of a shortest integral factor is shortest
for its own Gram, by substitution. We will shorten some sublist by
representing a residual. Its integrality and positive semidefiniteness
will suffice under the following tests.

\subsection{A ten-square criterion}
For an integral symmetric matrix \(G\) on seven generators put
\(B=G\bmod2\), \(r=\rank B\) over \(\F_2\), and set
\[
 q(x)=\widetilde x\tp G\widetilde x\bmod4,\qquad
 S(q)=\sum_{x\in\F_2^7}\mathrm i^{q(x)},\qquad \mathrm i^2=-1 .
\]
The value is independent of the integral lift of \(x\), and
\(q(x+y)-q(x)-q(y)=2x\tp By\bmod4\).

\begin{lemma}\label{lem:ten}
Every integral positive semidefinite \(G\) on seven generators
has an integral factor with at most ten rows if
\begin{equation}\label{eq:ten}
                 r\le4\qquad\text{or}\qquad \Im S(q)=16 .
\end{equation}
On eight generators, binary Gram rank at most three suffices for
eleven rows.
\end{lemma}

\begin{proof}
The integral kernel is saturated, so in a unimodular basis a
singular Gram splits into a positive definite part and a zero
block. Replace the latter by \(4I\), apply the positive definite
result and restrict back. The tests are unchanged since the basis
change permutes binary inputs and the added form vanishes modulo
four. In both ranks the rank criterion is \cite[Lemma 2.3]{KO02},
since reduction modulo two retains exactly the unimodular component
of a dyadic Jordan decomposition. We give the seven-variable
argument including the norm refinement.

By \cite[Theorem 2.1]{KO97}, a positive definite integral lattice
of rank seven embeds in a member of the genus of \(I_{10}\).
The two classes are \(I_{10}\) and \(E_8\perp I_2\)
\cite[proof of Lemma 2.3]{KO02}. Consider the second case. Write
\(a,b\in\F_2^7\) for the two unit-coordinate functionals, with
\(a(x)=a\tp x\) and similarly for \(b\). Then
\(d=a+b=\operatorname{diag} B\) belongs to \(P=\operatorname{im} B\),
since \(d(x)=x\tp Bx\) annihilates \(\ker B\). The projection
to \(E_8\) has binary pairing and norm modulo four
\[
 H=B+aa\tp+bb\tp,\qquad h(x)=q(x)-a(x)-b(x)\pmod4 ,
\]
using values in \(\{0,1\}\) for the two evaluations. The alternating
form \(H\) has image in \(P+\la a\ra\). Its rank is even, hence at
most four for \(r\le4\).

Suppose now \(r\ge5\) and \(\Im S(q)=16\). Translation by any
vector of \(\ker B\) multiplies \(S(q)\) by its phase, so \(q\)
vanishes there. Summing over differences gives
\[
 |S(q)|^2=\sum_u\mathrm i^{q(u)}\sum_x(-1)^{x\tp Bu}=2^{14-r}.
\]
Thus \(r=5\) or \(6\). We need only treat \(\rank H=6\) further.
Splitting according to the parity \(d(x)\) gives
\[
 S(h)=\Im S(q)+\Rea\sum_x(-1)^{a(x)}\mathrm i^{q(x)}.
\]
Indeed for odd \(q(x)\) one subtracts one, and for even \(q(x)\)
one subtracts \(2a(x)\). If \(a\notin P\), a translation on the
radical cancels the twisted sum. Otherwise \(\operatorname{im}H
\subseteq P\), so \(r=6\) and \(S(q)=16\mathrm i\). Choose
\(Bu=a,\ Bc=d\). The nonsingular quotient of \(B\) is nonalternating
since some \(q(x)\) is odd. It has an orthonormal basis over \(\F_2\).
Indeed one splits off unit lines and replaces a unit \(v\) orthogonal
to a symplectic pair \(x,y\) by the three orthonormal vectors
\(v+x,v+y,v+x+y\) in their joint span. In this basis the characteristic
class of \(c\) has six ones, so \(c\notin\ker B\) and \(d(c)=0\).
If \(q(u)\) were odd, then \(a(c)=d(u)=1=b(c)\), giving \(Hc=0\).
As \(\ker B\subseteq\ker H\) this contradicts \(\rank H=6\).
Thus \(q(u)\) is even and the twisted sum
\(\mathrm i^{-q(u)}S(q)\) is purely imaginary. In all rank-six
cases under consideration \(S(h)=16\).

Let \(W\) be the image of the projection in \(E_8/2E_8\), with
quadratic form \(Q(v)=(v,v)/2\bmod2\) and nonsingular ambient
polar pairing. The pairing restricted to \(W\) has rank \(\rank H\).
The sign sum of \(Q\) on \(W\), multiplied by the size of a fiber,
is \(S(h)\). We claim \(W^\perp\) contains a nonzero zero of \(Q\).
\begin{itemize}
\item If \(\rank H\le4\), then \(2\dim W-8\le4\).
For \(\dim W=6\), the plane \(W^\perp\) lies in \(W\), so \(Q\)
is linear on that plane. In smaller dimensions restrict to any
three-space in \(W^\perp\). The values of a quadratic sum to zero
modulo two on a three-space, ruling out seven ones.
\item If \(\rank H=6\), then \(S(h)=16\) forces \(Q\) to vanish
on the radical of \(W\), by translation. This suffices if
\(\dim W=7\). If \(\dim W=6\), then \(W\) is nonsingular with
positive sign sum. The ambient sign sum is \(16\), as checked
below. Multiplicativity gives positive sign sum on the complementary
plane, so it too contains a nonzero zero.
\end{itemize}

Here are details of the small ambient computation. Write
\[
 D_8=\{z\in\Z^8:\textstyle\sum z_i\equiv0\bmod2\},\qquad
 E_8=D_8\cup(\tfrac12\mathbf1+D_8).
\]
This even lattice has covolume one. A basis of roots consists of
\(\mathbf1/2\), the six successive differences on coordinates
\(2,\ldots,8\), and \(e_7+e_8\). The last seven generate \(D_7\)
of covolume two in their span, and the first root has first
coordinate \(1/2\). For basis \(b_1,\ldots,b_8\) enumerate
\(x=\sum_j\epsilon_j b_j\) for binary \(\epsilon_j\).
There are \(136\) with \(\norm{2x}^2\equiv0\bmod16\), giving
sign sum \(2\cdot136-256=16\). Starting at \(2e_1\bmod 2E_8\),
close under toggling bit \(j\) by \((x,b_j)\bmod2\). This is the
action of the integral reflection \(x\mapsto x-(x,b_j)b_j\).
The routine \texttt{e8\_check} uses doubled roots, identifies the
start by \(2x-4e_1\in4E_8\) and reaches all \(135\) nonzero singular
classes. Hence an isometry puts our perpendicular class at \(2e_1\).
Even pairing with \(2e_1\) rules out the half-integral coset, so the
projected lattice lies in \(D_8\subset I_8\). Together with the unit
coordinates this gives the required ten rows.
\end{proof}

\subsection{A least determinant and the binary catalogue}
Suppose a shortest factor on seven generators has at least fifteen
rows. Select fifteen of them. If necessary, replace the columns by
a basis of their integral span and extend this to seven rationally
independent integral columns in \(\Z^{15}\). A shorter factor for
the extension would shorten the original selection by restricting
and pulling back through integral coordinates. Thus there is a
positive definite seven-variable Gram of length fifteen. Choose one
of least determinant.

\emph{Every} fifteen-row realization \(A\) of this Gram has column
rank seven modulo two and modulo three. Indeed, for a dependence
modulo \(p\) normalize a nonzero coefficient to one and lift that
coefficient as one. Replacing its column by the lifted combination
is unimodular. Divide this column by \(p\). The new integral factor
still has length fifteen, since any shortening pulls back, while
the determinant of its Gram decreases by a factor \(p^2\).
The same minimality persists under unimodular changes of variables.

Write \(v_i\) for the binary row values. For any sublist, \(q(x)\)
is the weight of the evaluation word \((v_i\tp x)_i\) modulo four.
If an odd word occurs, precisely \(64\) of the \(128\) words, counted
with their inputs, are odd. Thus \(\Im S(q)=16\) is equivalent to
exactly \(24\) words of weight three modulo four. Every sublist of
size at least eleven must fail both tests in \eqref{eq:ten}.

We describe the exhaustive binary calculation. Code a binary vector
by the integer whose bit \(j\) is its coordinate \(j\), starting at
zero. Initially store the seven unit rows. A spanning child with
more than seven rows and avoiding all shortenings has a spanning
parent of the same kind. Choose the removed row by the following
invariant rule.
\begin{enumerate}
\item Prefer a zero, otherwise a row of highest multiplicity.
Exclude coloops, namely positions whose deletion destroys spanning.
Such a position supports a word of weight one and conversely.
Repeated values are always deletable, and a noncoloop exists.
\item Among remaining ties maximize lexicographically the counts,
at weights \(2,\ldots,8\), of evaluation words having a one at the
position. Allow all final ties.
\end{enumerate}
The rule commutes with row permutations and binary basis changes.
Hence reversing it at a stored representative reaches an equivalent
copy of each possible child. For each admissible appended row test
every sublist containing it, deleting zero through \(n-11\) old
positions at total size \(n\ge11\). All other sublists passed in
the parent. The code stores the binary Gram by adding packed outer
products modulo two. For the weight masks, appending \(v\) sends
the functionals with \(v\tp x=1\) from weight \(j\) to \(j+1\),
leaving all other weights fixed. The two low bits suffice for the
norm test. Binary elimination gives the rank.

Normalize by taking an ordered row basis greedily, sending it to the
unit basis and sorting the remaining codes. Ties here may leave
duplicate isomorphism types but cannot identify inequivalent lists.
The routine \texttt{binary\_census} gives
\[
\begin{array}{c|rrrrrrrrr}
 n&8&9&10&11&12&13&14&15&16\\ \hline
 \text{tried}&128&331&1890&7482&26729&51216&73536&22440&1054\\
 \text{stored}&8&66&352&1515&4752&8794&3695&377&0
\end{array}
\]
For the \(377\) records at fifteen, \texttt{binary\_checks} tests
isomorphism by extending the images of a row basis one vector
at a time. At each step compare multiplicities and word incidences
on every newly spanned point, including absence. The histograms
only prune this full test. There are twenty classes, numbered
\(0,\ldots,19\) in \texttt{BINARY\_TYPES}, with counts
\[
 (12,36,6,18,54,4,2,2,54,108,36,1,2,1,6,1,1,24,1,8).
\]

For a quadruple summing to zero modulo two, let \(u\) have arbitrary
signs on those positions and zeros elsewhere. The reflection
\(I-uu\tp/2\) takes \(A\) to another integral factor. With positive
signs its four binary rows acquire a common translate \(z\), the
reduction modulo two of half the integral row sum. Flipping signs
allows precisely the translates \(z+v\) with \(v\) in the span of
the four rows. A binary change of basis lifts integrally by elementary
operations.

Reserve the eight classes in the table below for the ternary test.
A further class reduces to these if there is a quadruple for which
\emph{every} possible \(z\) admits \emph{some} sign choice leading
outside the catalogue or to a class already reduced or reserved.
An outside image would contradict the necessary tests. Enumerating
all quadruples and all \(128\) translations adds first
\(\{7,11,12,13,15,16,17,18,19\}\), then \(\{9,10,14\}\).
Thus the number still to handle drops from twenty to eleven to
eight. This is a reduction of the existence problem. It need not
exclude a binary pattern in isolation.

\subsection{Extraction from ternary relations}
For \(0\ne t\in\ker_{\F_3} A\tp\), take the representative
with entries \(0,\pm1\). On any subset of its support replace the
chosen entries by \(-2\) times themselves to form \(u\). Keep
\(\norm u^2=k+3f\le9\), where \(k\) is the support size and \(f\)
the number of changes. Then \(u\tp A/3\) is integral. Its binary
value is the sum of the rows at unchanged support positions, since
three is odd.

For two lifts \(u,v\), allowing repetitions and overlap, require
\begin{equation}\label{eq:contraction}
         (u\tp v)^2\le(9-\norm u^2)(9-\norm v^2).
\end{equation}
Together with the two norm bounds this is exactly the condition
that the matrix with rows \(u\tp/3,v\tp/3\) have operator norm at
most one, by the two-by-two positive semidefinite test. We may
append up to two distinct coordinate rows outside the union of the
supports. These are orthonormal and orthogonal to the first two.
For the resulting matrix \(P\) the residual
\[
        A\tp(I-P\tp P)A=A\tp A-(PA)\tp(PA)
\]
is positive semidefinite and integral. An integral factor for the
residual is not assumed. If \eqref{eq:ten} holds, Lemma~\ref{lem:ten}
supplies one, for a total of at most \(10+4=14\) rows. The residual
pairing and norm are computed simply by subtraction. Also, when
\(k=6\) the reflection \(I-tt\tp/3\) is integral on \(A\).
It adds the binary support sum at all six positions. Test
\eqref{eq:ten} after removing up to four arbitrary rows of that
new factor.

\begin{lemma}\label{lem:fixed}
For each ordered binary list below, any ternary row array of column
rank seven surviving these tests has rank at most one on the four
specified positions \(U\). Some fifth position outside \(U\) keeps
the rank at most one. Only the fifth position may vary. Positions
are numbered from zero, and the first seven rows are always
\(1,2,4,8,16,32,64\).
\[
\begin{array}{c|l|l|r|r}
 \text{class}&\text{remaining binary codes}&U&\text{nodes}&\text{trials}\\ \hline
 0&0,0,0,0,57,92,110,115&7,8,9,10&54676&19181356\\
 1&0,0,29,46,79,118,118,118&7,8,12,13&23452&7098749\\
 2&0,0,51,85,105,126,126,126&7,8,12,13&5523&1471170\\
 3&0,15,15,15,60,86,106,127&7,8,9,10&12091&3559954\\
 4&0,15,55,55,55,91,108,113&7,9,10,11&11323&3137497\\
 5&0,30,57,75,94,114,114,114&7,8,9,10&1442&374462\\
 6&0,51,60,60,60,86,106,115&7,8,9,10&5044&1429386\\
 8&15,55,55,55,55,91,108,113&8,9,10,11&7979&2185516
\end{array}
\]
\end{lemma}

\begin{proof}[Exhaustive proof]
The program \texttt{ternary\_certificate.cpp} receives the binary
list, a traversal order and \(U\). To reproduce the order solve
\(Bx=\operatorname{diag}B\) for the full binary Gram. In each
case there are two solutions. Take first the rows on which at least
one solution evaluates to one. Within each group sort by increasing
multiplicity and then position. The order only affects running time
and the traversal counts.

For every pair of binary values for the two extracted rows,
\texttt{setup} records the sets of zero, one or two additional
coordinate deletions giving \eqref{eq:ten} after subtraction.
A superset of a successful deletion may be omitted. A lookup
succeeds only with a deletion disjoint from both supports. For
each support of size at most five, first test pairs of lifts of
the same relation, including identical lifts. The signs cancel in
their dot product. This includes every feasible self-pair, since
\eqref{eq:contraction} with \(v=u\) implies \(2\norm u^2\le9\).
For size six apply the reflection test. Record which supports
survive this preliminary step.

Process the ternary rows successively. Keep the independent rows as
a basis of the prefix span. A new independent row, when the rank is
below seven, is its own pivot. Otherwise, or as a second choice, a
dependent row is described by a relation with coefficient one on
that row and arbitrary signed support on preceding pivots. These
coordinates in the ternary span do not change the binary list.
Row signs preserve the binary list, and the tests commute with row
signs since they transform both lifts by the same coordinate signs.
A pivot absent from all earlier dependent rows still has a free
sign. Set each such pivot's first coefficient positive. Among the
previously used pivots present, set the first coefficient positive
using the new row sign, then adjust the newly used pivots.
All remaining signs are tried.

At prefix nullity \(a\) the table contains the whole kernel of
\(3^a\) words, initially just zero. For a new pivot relation \(x\)
the new words, up to sign, are \(x+y\) for every old word \(y\).
Store both signs. This gives all \(3^{a+1}\) words, since the
new relation has coefficient one at the new position and the old
kernel has coefficient zero there. In the support and negative-sign
masks, equal nonzero entries add to the opposite sign and opposite
entries cancel. Reject a forbidden support. Otherwise try every lift of
each new word against all previous lifts, including earlier ones
in this extension. On a changed coordinate the multiplier is
\(1-3f_i\) for a bit \(f_i\), so expanding
\((1-3f_i)(1-3g_i)\) gives the dot product used by the program.
Supports larger than nine admit no lift in the test. At most
\((3^8-1)/2=3280\) words up to sign occur on a branch, each with
at most \(\sum_{j\le(9-k)/3}\binom kj\le7\) lifts for \(1\le k\le9\).
The array capacity is checked on insertion.

Label each nonzero row projectively by its pivot coordinates with
the first nonzero coordinate normalized to one, and zero separately.
These labels test the conclusion directly. When the last row is
dependent we may return early if the conclusion already holds.
At nullity eight the remaining rows must all be independent to
reach rank seven. Give them fresh pivot labels and assert the
conclusion. Thus every branch either shortens or satisfies the
claim. The table counts recursive nodes and dependent-row trials
after the preliminary support test on the pivot relation. No count
is a stopping rule. Across the eight cases there were \(121530\)
nodes, \(38438090\) trials and no failing leaf.
\end{proof}

\subsection{From the fixed positions to a rational line}
The next argument lifts the rank constraint through every power
of three. Start with a shortest realization of one of the eight
ordered lists at the least determinant and put \(D=A_U\).
For a signed triple \(t\in\Z^4\) with \(t\tp D\equiv0\bmod3\),
the reflection \(R_t=I-2tt\tp/3\) acts integrally on \(D\).
It preserves the Gram of \(A\) by orthogonality and each binary
row separately since the change in every entry is even. The determinant argument still applies
to the whole realization, so Lemma~\ref{lem:fixed} gives rank at
most one modulo three on \emph{the same four positions} after
every such move.

No row vanishes over \(\Z\), by minimality. If \(D\equiv0\bmod3\),
let \(3^a\) be the highest common power dividing all its entries.
A signed triple with \(t\tp(D/3^a)\not\equiv0\bmod3\) exists by
varying one sign at a nonzero row of the reduction. Then \(R_tD\)
has common valuation exactly \(a-1\). Repeating, we reach rank one
modulo three.

Choose a column \(c\) nonzero modulo three. At each point allow
only triples perpendicular to the current \(\bar c\) modulo three
and outside its line. For all \(80\) nonzero \(v\in\F_3^4\),
\begin{equation}\label{eq:triples}
 \operatorname{span}\{t\in v^\perp:|\operatorname{supp}t|=3,\
                         t\notin\la v\ra\}=v^\perp .
\end{equation}
The routine \texttt{triple\_span} checks rank three by elimination
on these subsets of the \(32\) signed triples. The rank-one
condition makes each such move integral on all columns.
Since \(c'\) differs from \(c\) by a multiple of \(t\),
\(\bar c'\ne0\) and the rule continues to apply.

Fix any other column \(y\). We prove by induction on \(k\) that
one integer \(\alpha\) works throughout the orbit, in the sense that
\(z=(y-\alpha c)/3^k\) is integral at every point. Start with
\(k=0,\alpha=0\). On each allowed edge \(z'=R_t z\) is integral
by the induction hypothesis at its endpoint. Thus \(t\tp z\equiv0
\bmod3\) for \emph{every} allowed triple at its start.
By \eqref{eq:triples}, \(\bar z=\beta\bar c\). Reducing modulo
the line of \(t\) identifies both \(z,z'\) and \(c,c'\), with the
latter class nonzero over \(\F_3\). Hence the digit \(\beta\)
is identical at both ends and so throughout the orbit. Replacing
\(\alpha\) by \(\alpha+3^k\beta\), using any integer lift of the
digit, proves the next assertion. Every two-by-two minor of
\((c,y)\) is divisible by all powers of three. The minors vanish,
so \(D\) has rational rank one. The preliminary reflections were
invertible over \(\Q\). We have proved this rank assertion for
\emph{every} realization of the selected binary list.

At a point with rank one modulo three, take the fifth position
from Lemma~\ref{lem:fixed}. Its row and two of the four admit a
signed sum zero modulo three. Indeed for a nonzero fifth value
on the ternary line take two nonzero values if available, otherwise
one nonzero and a zero. For a zero fifth value take two nonzero
values with cancelling signs or two zeros. The program checks all
\(80\cdot3\) choices of the four coefficients and the fifth.
Reflect in this triple, now on the full array. The binary list
is unchanged. Two unchanged nonzero integral rows in \(U\) pin
the rational line, so the four rows after reflection are on the
same line as before. Comparing one changed row before and after
shows that the signed sum lies on the line and hence the fifth
row does too.

The five rows are integral multiples of a primitive vector.
Lagrange's four-square theorem replaces the sum of their squared
coefficients by at most four squares. This contradicts shortest
length and proves \(g_{\Z}(7)\le14\).

\subsection{Why this finite implication stops at fourteen}
Delete position seven from class zero, obtaining fourteen rows.
Use the following basis for a proposed ternary relation space, with
each word encoded by its support and negative-sign masks in the
new numbering starting at zero.
\[
\begin{gathered}
 (15480,0),\ (7281,3168),\ (7282,3168),\ (7284,3168),\\
 (6320,0),\ (6448,0),\ (6704,0).
\end{gathered}
\]
These independent words specify the kernel of the transpose of a
rank-seven array. The routine \texttt{fourteen\_row\_control}
enumerates all \(1093\) words up to sign, \(38\) six-position
reflections, \(1028\) lifts and \(158619\) contraction pairs,
including repetitions. The original and reflected lists pass the
deletion tests with budget three. No pair gives a shortening even
with one further disjoint coordinate. Yet every four positions
have ternary rank at least two. For a set \(J\) this rank is
\(|J|-7+\rank C_{J^c}\), where \(C\) has the seven kernel words as
rows and the subscript restricts its columns. Indeed the kernel
supported on \(J\) has dimension \(7-\rank C_{J^c}\).
The binary and ternary arrays lift simultaneously by the Chinese
remainder theorem. This counterexample to the finite implication
makes no assertion that any lift has length fourteen.

\subsection{Eight variables by binary projection}\label{sec:eight}
Write \(P(x)=xx\tp\) over \(\F_2\). We show that every list of
\(33\) vectors in \(\F_2^8\), allowing zeros and repetitions, has
a sublist of size at least twelve whose sum of outer products has
rank at most three. By Lemma~\ref{lem:ten} its integral Gram in a
factor then costs at most eleven rows. This suffices by substitution
and uses no ternary search.

\begin{lemma}\label{lem:dependencies}
A nonempty set of at most ten distinct nonzero vectors satisfying
\(\sum_x P(x)=0\) is either the seven nonzero points of a linear
three-space or an affine three-flat missing zero.
\end{lemma}

\begin{proof}
Write the \(m\) points as columns in coordinates of their span of
dimension \(a\). The row space is self-orthogonal, so \(2a\le m\)
and \(m\le2^a-1\). If \(2a=m\), the self-dual row space contains
the all-ones word, since every row has even weight. Hence all points
lie in an affine hyperplane missing zero. These facts exclude
\(m\le6\) and force the stated configurations at seven and eight.
For \(m=9,10\) with \(a=4\), take the complement in the fifteen
nonzero points. For \(m=10,a=5\), take the complement in the affine
four-flat. In each case this leaves a nonempty dependency of size
at most six, impossible. Indeed on a full affine flat of dimension
at least three every entry of \(P\) sums to zero by degree at most
two, and the zero point never contributes.
\end{proof}

Suppose a list avoids the asserted sublist. Project along any
nonzero direction to dimension seven. No sublist of size at least
twelve can now have Gram rank at most one, since restoring the
missing row and column of the Gram raises rank by at most two.
Take a basis \(P(b_j)\), \(1\le j\le r\), from the projected
outer products for their span \(W\subseteq\Sym_7(\F_2)\). Put
\(c=28-r\). Let \(T\) be the support in this basis of the sum
of all \(33-r\) remaining products and \(t=|T|\). Define
\[
 Y=\{v\in\F_2^7:P(v)\in W\},\qquad
 F(v)=\text{support of \(P(v)\) in the chosen basis}\quad(v\in Y).
\]
All remaining positions together with the basis positions in
\(T\triangle F(v)\) give Gram \(P(v)\). Thus
\begin{equation}\label{eq:proj}
          |T\triangle F(v)|\le11-(33-r)=6-c=:K .
\end{equation}
Testing zero gives \(r\ge22\) and \(t\le6\), so we can test a
basis point outside \(T\). This gives \(t\le K-1=5-c\) and
\(r\ge23\).

We use that a nonzero Boolean polynomial function of degree
at most \(j\le7\) on seven bits has weight at least \(2^{7-j}\).
For a nonconstant function choose a nonzero first difference.
Each input where the difference is one has exactly one extension
contributing to the original weight. Induct on the dimension and
degree, starting at constants. The set \(Y\) is cut out by \(c\)
quadratics obtained by evaluating a basis of the annihilator of
\(W\) on \(P(v)\). Extend each basis coordinate linearly from
\(W\) and evaluate it on \(P(v)\). Multiplying by the indicator of
\(Y\), the product of one plus each defining quadratic, gives
degree at most \(2+2c\). The resulting function is one at its
own basis point and zero at every other basis point and at zero.

Call any point of \(Y\) other than zero and the basis points an
extra point. It need not occur in the list. Together with the
basis points indexed by \(F(v)\) it gives a dependency. Thus
\(6\le w=|F(v)|\le K+t\), by Lemma~\ref{lem:dependencies} and
\eqref{eq:proj}. When \(c=1,2\), the dependency has size at most
ten, so \(w=6\) or \(7\). A given dependency in this description
has precisely one extra point.

\emph{Codimension zero.} All \(128\) points belong to \(Y\).
Each coordinate shifted by the corresponding bit of \(T\) is
still nonconstant, with weight at least \(32\). Summing
\eqref{eq:proj} would give \(28\cdot32\le128\cdot6\).

\emph{Codimension one.} Here \(r=27\), \(K=5\), \(t\le4\).
The degree-four bound requires each basis point to occur in at
least seven extra supports. Put \(j=|T\cap F(v)|\), so that
\(w+t-2j\le5\). Call the basis points indexed by \(T\) fixed.

If \(t=0\) no extra is possible. For \(t=1\) each dependency is
linear with zero removed and contains the fixed point \(a\).
For any extra \(v\), the point \(v+a\) is a basis point. Any
dependency of this kind containing \(v+a\) also contains \(v\),
so that basis point occurs just once. For \(t=2\) every dependency
contains both fixed points \(a,b\). Choose an extra \(v\ne a+b\),
possible since there are at least seven. In either the linear
or affine case \(v+a+b\) is a nonzero basis point. Together with
\(a,b\) it recovers \(v\) by addition in every such dependency,
again contradicting seven occurrences.

For \(t=3,4\) take a basis point \(p\) outside the span of the fixed
points, possible since \(27>15\). At \(t=3\) a linear three-space
through \(p\) must contain at least two fixed points, so there are
at most three choices. An affine three-flat through \(p\) must
contain all three fixed points, giving at most one choice. At
\(t=4\) a linear three-space through \(p\) contains at least three
fixed points. These must form the nonzero part of a plane since
\(p\) lies outside their span. At most one such triple exists
among four distinct points, as distinct planes share at most one
nonzero point. Each affine three-flat through \(p\) contains at
least three fixed points and is determined by \(p\) and a triple.
In either case \(p\) occurs in at most five extra supports.

\emph{Codimension two.} Here \(r=26\), \(K=4\), \(t\le3\).
Degree at most six forces each basis point to occur in an extra
support. Thus there are at least four extras, and \(w+t-2j\le4\)
allows only
\[
                 (t,w,j)=(2,6,2),\ (3,6,3),\ (3,7,3).
\]
For \(t=2\), or three dependent fixed points, all dependencies
are linear three-spaces minus zero through a fixed two-space.
An affine flat missing zero cannot contain three points summing
to zero. The three shared nonzero points must be basis points
because distinct dependencies have distinct extras. The parts
outside this plane are pairwise disjoint, each adding three basis
points. This would give \(26=3+3e\) for an integer \(e\).

For three independent fixed points there is at most one linear
three-space, their span. The affine three-flats share the affine
plane generated by the three points. There are at least two such
flats. Distinct ones intersect exactly in that plane, whose four
points must therefore be basis points. Each adds three other
basis points. The optional linear three-space intersects each
flat exactly in the common plane, since the flat misses zero
and cannot equal the linear space. It adds two further basis
points, the seventh nonzero point being its extra. Neither
\(4+3e\) nor \(6+3e\) can be \(26\).

We have excluded ranks \(26,27,28\) for every projection.
Now \(K\le3\) and \(w\le2K-1\le5\) excludes extras altogether.
The distinct nonzero projected points have independent outer
products and are exactly the basis points. Removing one copy
of each to form the complementary sum shows that
\begin{equation}\label{eq:fibers}
 \#\{\text{nonzero projected values of even positive multiplicity}\}
                  =t\le r-23 .
\end{equation}

\subsection{Counting pairs before projection}
Let \(s\) be the number of distinct nonzero original values and
\(R\) the rank of their outer products. Choose a basis as before.
Let \(T_0\) be the support of the sum of the \(33-R\) complementary
products. Taking these positions and the basis rows in \(T_0\)
gives zero Gram. There are at most eleven selected positions and
\(R\ge23\) by projection, so add three unused basis rows. Rank
remains at most three. Avoidance gives \(R\ge25\) and
\(|T_0|\le R-25\).

Adjoin zero to the \(s\) distinct values. Each unordered pair
coalesces along exactly one of the \(255\) directions, and every
fiber has size at most two. Subtracting the zero image, the mean
number of distinct nonzero projected points is
\[
                    s-\binom{s+1}{2}/255\le25 .
\]
Since \(25\le R\le s\le33\), this forces \(s=25\) or \(26\).
If an original nonzero value were outside the chosen basis list,
realize its outer product using the complementary positions and
the symmetric difference of \(T_0\) with its basis support. Add
two unused basis rows, keeping rank at most three. As before, the
symmetric difference has size at most \(R-24\), so the support
has size at most \((R-25)+(R-24)\le3\), contradicting
Lemma~\ref{lem:dependencies}. Hence \(R=s\). At most \(s-25\)
nonzero values have even positive multiplicity.

Among \(25\) odd-multiplicity values the \(300\) unordered pairs
have only \(255\) possible differences. Two pairs with equal
difference are disjoint. Project along that difference. They
yield two distinct nonzero fibers of even multiplicity and the
projected rank is at most \(s-2\le24\). This contradicts
\eqref{eq:fibers}, which permits at most one. The sublist of
at least twelve rows therefore exists, completing the proof of
Theorem~\ref{thm:small}.

\section{Limits of the growth arguments}\label{sec:ceilings}

Two steps in Theorem~\ref{thm:waring} discard information. The
embedding criterion uses no initial integral factor. The counting
argument charges every competitor at a given trace, including
different factors of the same Gram. We quantify both losses.
Throughout this section \(\log=\log_2\).

For a rank-\(d\) integral lattice use the squared dual pivots \(z_j\)
of Theorem~\ref{thm:embed}. Let \(\tau_d\) be the infimum of
\(T>0\) such that every such lattice admitting a projected shortest
basis with \(\max_j z_j\le1/T\) embeds in some \(I_N\).
For integer \(L\ge0\) write \(F_d(L)\) for the number of distinct
representable Grams of trace \(L\) in \(d\) variables. Let \(S_N(L)\)
count vectors in \(\Z^N\) of squared norm \(L\), and \(U_{d,h}(L)\)
count the orbits of \(h\)-by-\(d\) arrays of that squared Frobenius
norm under row permutations and independent row signs. Equivalently
the latter count multisets of at most \(h\) nonzero rows up to sign.

\begin{mainthm}[Method limits]\label{thm:ceilings}
The following estimates hold as the dimension tends to infinity.
\begin{enumerate}
\item \(\tau_d=\Theta(d\log d)\). For every sufficiently large
\(d\) there are nonrepresentable integral lattices with all
\(z_j=(1+o(1))/t\) for \(t\asymp d\log d\), uniformly over
all shortest choices. In a second family even an entire basis
of the dual has squared norms \(O(1/(d\log\log d))\) before
projection, with no integral representation.
\item The largest row count \(h\) for which some trace \(L\)
gives \(F_d(L)>S_{hd}(L)\) has order \(d^2/(\log d)^2\).
The same order holds with \(U_{d,h}(L)\) in place of \(S_{hd}(L)\).
\end{enumerate}
\end{mainthm}

The counterexamples in part~(1) are outside the representable
class. Part~(2) compares cardinalities without proving surjectivity
of the Gram map from short factors. Neither part decides the
\textbf{open} question \(g_{\Z}(d)=\Theta(d^2)\).
We also give a separate obstruction for a relaxation of the
packing argument in Appendix~\ref{sec:packing}.

\subsection{Two counting estimates}
For \(D\) signed integer slots and absolute sum at most \(a>0\),
the logarithm of the count is at most
\begin{equation}\label{eq:both-counts}
 \min\{a\log(6(1+D/a)),\,D\log(6(1+a/D))\}\le8\sqrt{Da}.
\end{equation}
Use the slack count in \eqref{eq:signed}, bounding
\(\binom{D+\floor a}{D}\) from either side with at most
\(\min(D,\floor a)\) sign bits. Both estimates increase with
\(a\). For the last inequality put \(u=\max(a/D,D/a)\) and use
\(\log(6(1+u))\le4+\log u\le8\sqrt u\), by
\(\ln y\le y-1\) at \(y=\sqrt u\) and \(\ln2\ge1/2\).
Zero budget gives one possibility. A squared norm budget implies
the same absolute sum budget by integrality.

We also need an ensemble of integral matrices. For \(n\) large,
put \(D=n(n+1)/2\), \(a=\floor{\sqrt n}\) and
\(P=tI+E\) with \(t\) a positive integer. Choose the upper
triangle of the symmetric \(E\) independently and uniformly in
\(\{-a,\ldots,a\}\). With probability at least \(1/2\),
\begin{equation}\label{eq:round-matrices}
                  (t-8n)I\preceq P\preceq(t+8n)I .
\end{equation}
Indeed the proof of \eqref{eq:volume} applies to \(E/a\), since
the entries are centered and bounded by one. The two-sided tail
at \(4\sqrt n\) for a unit quadratic evaluation is at most
\(2\exp(-4n)\), and the \(1/4\)-net costs at most \(9^n\),
doubling the norm bound. Thus at least
\((2a+1)^D/2\ge n^{D/2}/2\) distinct matrices satisfy
\eqref{eq:round-matrices}.

\subsection{An extension forcing few active rows}
Put \(k=\floor{\log n}\ge8192\), \(t=n\floor{k/256}\) and
\(H=1792t\). The logarithm of the number of Grams of \(H\)-by-\(n\)
integral arrays of trace at most \(2nt\) is at most
\[
       2nt\log(6(1+Hn/(2nt)))<26nt<Dk/2-1
\]
by \eqref{eq:both-counts} and \(t\le nk/256\).
Every \(P\) in \eqref{eq:round-matrices} has trace at most \(2nt\).
Choose one that no such array realizes. We will force any
representation of an extension to use at most \(H\) rows on \(P\).

Choose columns of \(W\) independently as integral representatives
of uniform classes in \(\Z^n/P\Z^n\). We claim that \(A=P^{-1}W\)
can satisfy
\begin{equation}\label{eq:shear-cost}
 \norm x^2+\operatorname{dist}(A\tp x,\Z^n)^2\ge n/256
                       \quad(0\ne x\in\Z^n).
\end{equation}
Only \(0<\norm x^2<n/256\) needs checking. For such \(x\) the
character \(w\mapsto x\tp P^{-1}w\bmod1\) is nontrivial since
\(0<\norm{P^{-1}x}<1\). Its value is uniform on a cyclic subgroup
of order \(m\ge2\). At least a third of the residues lie in
\([1/4,3/4]\), by counting from \(\ceil{m/4}\) to \(\floor{3m/4}\)
and checking \(2\le m\le5\) directly. For the number \(Z\) of hits
among the \(n\) columns, \(\mathbb E 2^{-Z}\le(5/6)^n\).
Failure forces \(Z<n/16\), costing at most \(2^{n/16}(5/6)^n\).
There are fewer than \(2^{11n/256}\) candidate vectors by
\eqref{eq:both-counts}. The union bound is below one since
\(27/256<1/4\) and \(2(5/6)^4<1\).

Round \(A\tp PA\) entrywise to a symmetric integral \(R\) and put
\[
 G=\begin{pmatrix}P&W\\W\tp&(t+10n)I+R\end{pmatrix},
 \qquad S=(t+10n)I+R-A\tp PA .
\]
The rounding error has operator norm at most its Frobenius norm,
which is at most \(n/2\). Thus \((t+9n)I\preceq S\preceq(t+11n)I\), and
\(G\) is positive definite. An integral factor \([X\ Y]\) would
give \(X\tp X=P\) and \((Y-XA)\tp(Y-XA)=S\).
Summing over paired rows \((x\tp,y\tp)\) gives
\[
       \sum(\norm x^2+\norm{y-A\tp x}^2)=\tr(P+S)\le7nt .
\]
By \eqref{eq:shear-cost} at most \(7nt/(n/256)=1792t\) rows of
\(X\) are nonzero, regardless of the number supported only on
\(Y\). Deleting zero rows from \(X\) and padding to \(H\) contradicts
the choice of \(P\).

\subsection{Every projected shortest basis}
The squared dual norm in integral coordinates is
\[
 x\tp P^{-1}x+(y-A\tp x)\tp S^{-1}(y-A\tp x).
\]
As long as earlier vectors lie in the tail \(x=0\), a projection
with \(x\ne0\) costs at least \(1/(t+8n)\). Until that tail is
exhausted, some tail coordinate projects nontrivially at cost at
most \(1/(t+9n)\). Thus all shortest choices exhaust the tail
first, leaving metric \(P^{-1}\) on the quotient. For rank \(2n+1\)
adjoin an orthogonal primal line of squared length \(t+10n\) and
include its dual in the tail. Restriction still forbids representation.

In the tail and then in the quotient the respective coordinate
metrics are between \(\alpha I\) and \(\beta I\), where
\[
          \alpha=1/(t+11n),\qquad\beta=1/(t-8n)<2\alpha
\]
since \(t\ge32n\). Projection off any subset of coordinate axes
preserves these inequalities on the remaining coordinates, by
minimizing over the deleted real coordinates. A nonzero integral
vector other than a signed coordinate vector costs at least
\(2\alpha\), while each coordinate costs at most \(\beta\).
Inductively every shortest choice, including ties, is a coordinate
in the current quotient. Thus all pivots are in
\([\alpha,\beta]\subset(0,2/t]\). For \(d=2n,2n+1\) we have
\(t/2\ge d\log d/4096\) since \(\floor{k/256}\ge k/512\) and
\(\log d\le k+3\). The first line of \eqref{eq:table} gives the
matching sufficient order for \(\tau_d\).

In fact \(\max_j z_j=\max_{0\ne U\subseteq\Lambda}\mu(U^*)\)
over sublattices. One direction is \eqref{eq:dual}. For the other
take the first dual basis vector pairing nontrivially with \(U\).
Earlier ones vanish on its span, so its restriction is a nonzero
element of \(U^*\) of squared norm at most the pivot.
Consequently testing all sublattices gives the same obstruction.

There is still a conditional route to \(g_{\Z}(d)=O(d^2)\).
If already representable rank-\(r\) lattices with all
\(z_j\le1/(Cr)\) cost at most \(C'r^2\) rows, the induction of
Section~\ref{sec:trace} gives \(\max(C,C')d^2\). A failing pivot
lets us keep fewer than \(Cr\ell\) rows, and
\(r\ell+(r-\ell)^2\le r^2\). Retention alone cannot suffice.
For \(t\) stacked copies of \(I_r\), a restriction meeting \(a\)
coordinate positions keeps \(ta\) rows and drops exactly \(a\)
dimensions. Repeating to rank zero spends \(tr\), though four
squares give a factor with at most \(4r\) rows.

\subsection{A short basis before projection}
We next find a nonrepresentable \(P\) satisfying
\eqref{eq:round-matrices} at a different scale. Put
\[
 w=\floor{\log n},\quad J=\floor{\log w}\ge2^{17},\quad
 t=n\floor{J/4096},\quad B=2t/n .
\]
The standard dual basis then has squared lengths at most
\(1/(t-8n)\), with \(t\asymp n\log\log n\).
On the event \eqref{eq:round-matrices}, every factor, after
removing zeros, has positive integer row weights \(p=\norm a^2\)
of total at most \(Bn^2\).

For each \(s=2^j\), \(\ceil{J/2}\le j\le J-2\), put
\(k=\floor{n2^{-4s}}\ge1\), \(\rho(p)=\max(0,\log(n/p))\)
and
\[
                  R_s=\sum_{p>k}p(5+\rho(p)),
\]
summing over the rows of the factor. We show that with high
probability no such factor has small \(R_s\) at even one scale.

For the light rows \(p\le k\), sample a matrix \(aa\tp/p\)
with probability \(p/(Bn^2)\) for each row, and zero with the
remaining probability. Its Frobenius norm is at most one.
Multiply the average of \(m=B^2n2^{2s}\) independent samples by
\(Bn^2\). The expectation is the light Gram, and independence
bounds the expected squared Frobenius error by
\(B^2n^4/m=n^3 2^{-2s}\). Hence the light Gram lies within
\(n^{3/2}2^{-s}\) of a member of a fixed list. A sample is
specified by a vector of absolute sum at most \(k\), including
zero. By \eqref{eq:both-counts} the logarithm of the list size
is at most
\[
 mk\log(6(1+n/k))
 \le B^2n^2(4s+4)2^{-2s}\le sn^2/128 .
\]
Use monotonicity to replace \(k\) by \(n2^{-4s}\), then
\(B\le J\le s\) and \(2^{2s}\ge1024s^2\) for \(s\ge16\).

The ordered heavy weights have at most \(2^{Bn^2}\) possibilities,
counting all compositions of totals up to \(Bn^2\) with the empty
list. At weight \(p\) the row choices number at most
\([6(1+n/p)]^p\le2^{p(5+\rho(p))}\).
Thus the logarithm of the number of heavy sums with
\(R_s\le sn^2/8\) is at most \(Bn^2+sn^2/8\).

For any center, the Frobenius ball of radius \(n^{3/2}2^{-s}\)
contains at most \((32\sqrt n\,2^{-s})^D\) integral matrices
of our ensemble, with \(D=n(n+1)/2\). Indeed subtract any one
of them if the ball is nonempty. In the independent entries,
differences have absolute sum at most \(2\sqrt D\,n^{3/2}2^{-s}\).
The second estimate in \eqref{eq:both-counts} bounds the count by
\((6(1+2\sqrt{2n}\,2^{-s}))^D\), and \(\sqrt n\,2^{-s}\ge1\).
Dividing by the ensemble size, at least \((\sqrt n)^D\), the
probability of lying within this error of any allowed sum is at most
\[
 2^{Bn^2+sn^2/8+sn^2/128-(s-5)D}\le2^{-sn^2/8},
\]
since \(B\le J/2048\le s/128\) and \(s\ge16\).
Summing over at most \(J\le n\) scales costs less than \(1/2\).
Fix \(P\) satisfying \eqref{eq:round-matrices} outside this union.

Any factor would have \(R_s>sn^2/8\) at every scale. But if
\(s_0\) is the first scale at which a row is heavy, then
\(p>n2^{-4s_0}\), so \(\rho(p)\le4s_0\).
Its contribution to \(\sum_s R_s/s\) is at most
\(2p(5+\rho(p))/s_0\le18p\) by the geometric series.
There are at least \(J/3\) scales. Hence
\[
        Jn^2/24<\sum_s R_s/s\le18Bn^2\le18Jn^2/2048,
\]
a contradiction. This proves part~(1) of Theorem~\ref{thm:ceilings}.
No sharp threshold for a full short dual basis is claimed.

\subsection{The comparison at a fixed trace}\label{sec:trace-count}
For \(w=\floor{\log d}\ge128\) put
\[
           H_0=\ceil{2^{24}d^2/w^2},\qquad N=H_0d .
\]
We first show \(F_d(L)\le S_N(L)\) for every \(L\).
At zero both counts equal one. For \(1\le L\le4d^2\) put
\[
         \rho=\log(N/L),\qquad B=2^{12},\qquad b_0=BL/H_0 .
\]
Then \(\rho\ge3w/4\), \(b_0\le\min(d,L)\) and \(N\ge BL\),
using \(2\log w\le w/4\). For each representable Gram take any
factor and discard zero rows. Its heavy rows of squared norm
\(p>b_0\) have total weight \(c\), and its light groups
\(b_j/2<p\le b_j=b_0 2^{-j}\), \(j\ge0\), have respective total
weights \(s_j\). Fix these totals.

The heavy rows number at most \(\floor{H_0/B}\). After padding,
\eqref{eq:both-counts} bounds the logarithm of their array count by
\[
         c\log(12N/(Bc))\le c(\rho-8)+2(L-c),
\]
using \(c\log(L/c)\le2(L-c)\) and interpreting zero totals by
continuity. In light group \(j\) we have at most
\(\floor{2s_j/b_j}\) rows. The same argument gives at most
\[
 s_j\log(6(1+2d/b_j))\le s_j\log(18d/b_j)\le s_j(\rho-7+j)
\]
for the logarithm of its array count. But the entrywise absolute
sum of its Gram is at most
\(\sum_a\norm a_1^2\le\sum_a p^2\le b_js_j\), with \(\norm a_1\)
the absolute sum of the entries of row \(a\). Thus the logarithm
of the Gram count is also at most \(8d\sqrt{b_js_j}\), by
\eqref{eq:both-counts} in \(d^2\) slots. Use the smaller bound
in each group. If the latter bound exceeds \(s_j(\rho-7)\), then
\[
     s_j<256d^2 b_j/w^2\le 2^{-4}2^{-j}L,
\]
since \(\rho-7\ge w/2\). Therefore the excess over
\(\sum_j s_j(\rho-7)\) costs at most
\(2^{-4}L\sum_{j\ge0}j2^{-j}=L/8\).

Adding group Grams determines the full Gram. The logarithmic count
for this allocation is at most \(L(\rho-5)+L/8\).
Only \(1+\floor{\log L}\le L\) light groups can occur.
With the heavy group this gives at most \(\binom{2L}L\le2^{2L}\)
allocations. Consequently
\begin{equation}\label{eq:small-trace}
       \log F_d(L)<L\log(N/L)\qquad(1\le L\le4d^2).
\end{equation}
Using \(L\) signed unit slots gives
\(S_N(L)\ge2^L\binom NL\ge(2N/L)^L\).

For larger traces we record bounds valid also for any slot count
\(N\) between \(H_0d\) and \(2^{10}d^3\).
Put \(D=d(d+1)/2\le9d^2/16\). Each Gram entry has magnitude at
most \(L\), so
\[
 \log F_d(L)\le D\log(3L),\qquad
 D\log(3N)\le D(3w+15)<2wd^2 .
\]
We have \(N\ge16wd^2\) by \(2^{24}2^w\ge16w^3\), which holds at
\(128\) and persists by induction. For \(4d^2\le L\le N\),
\(L\log(2N/L)\) is concave and its endpoint values are at least
\(3wd^2\) and \(N\), respectively. For \(L\ge N\), choose the
first \(N-4\) entries independently from \(0,\ldots,
\floor{\sqrt{L/N}}\), then fill the remainder by four squares.
Thus, with \(a=\log(L/N)\ge0\),
\begin{equation}\label{eq:padded-sphere}
 \log S_N(L)\ge(N-4)\max(1,a/2)
 \ge(N-4)(1/2+a/4)>D\log(3N)+Da .
\end{equation}
This proves the labelled comparison.

\subsection{Quotienting by signs and permutations}
Take \(w\ge32768\), retain \(H_0\) and put \(H=2^{512}H_0\).
Then
\[
 d\le H_0\le d^2/32,\qquad H\le d^3,\qquad
 \log(2H)\le4w,\qquad H\ge8w+8,
\]
by \(2^w\le d<2^{w+1}\) and \(2^{24}/w^2\le1/64\).
We prove \(F_d(L)\le U_{d,H}(L)\) for every \(L\). For \(L\le H\)
this follows since a nonzero row costs at least one.

Suppose \(H<L\le wH/64\). Let \(E\) count the multisets at trace
\(L\) with more than \(H\) nonzero rows up to sign. Put
\(q=w/(16d)\), \(z=2^{\floor{w/2}}\), so \(zq\le1/2\).
Give each nonzero row up to sign weight \(zq^p\), with
\(p\) its squared norm. The sum of the weights is at most
\[
 z\left(1+2\sum_{j\ge1}q^{j^2}\right)^d
 \le z(1+4q)^d\le z2^{8dq}\le2^w\le d .
\]
The product of \((1-zq^p)^{-1}\) over the row types therefore
has logarithm at most \(4d\), since \(-\log(1-y)\le4y\) for
\(0\le y\le1/2\). One may truncate to \(p\le L\). Each multiset
counted by \(E\) contributes at least \(z^Hq^L\), whence
\[
 E\le 2^{L(\log(d/w)+4)-(w/2-1)H+4d}
   \le 2^{L(\log(d/w)-20)}
\]
using \(24L\le(3w/8)H\) and \(H\ge d\).

We need at least this many redundant orbits among the short
competitors. Put \(s=L-4\), \(h=\ceil{s/w}\), and let
\(\mathcal B\) consist of the orbits of \(h\)-row arrays with
entries \(0,\pm1\) and \(s\) occupied slots. We have \(hd\ge s\),
\(h\le2L/w\), \(h+4\le H\). An orbit has size at most \(2^h h!\),
so
\[
 \log|\mathcal B|\ge s\log(2d/w)-h\log(2h)
                  \ge L(\log(d/w)-8)
\]
by \(h\log(2h)\le8L\) and \(4\log(2d/w)\le L\).
Drop zero rows. To each multiset append either four copies of
\(e_1\) or one copy of \(2e_1\). Both maps are injective by
multiset cancellation. Their images are disjoint since the
original entries have magnitude at most one. Each pair produces
the same Gram. Deleting one image thus preserves all short Gram
images, even if distinct pairs also collide. Hence
\[
     F_d(L)\le U_{d,H}(L)-|\mathcal B|+E\le U_{d,H}(L).
\]

If \(wH/64<L\le4d^2\), the unit-slot estimate at height \(H\)
loses at most \(H\log(2H)\) on passing to orbits. Thus
\[
 \log U_{d,H}(L)\ge L\log(H_0d/L)+513L-4wH>L\log(H_0d/L)
\]
and \eqref{eq:small-trace} applies. This range may be empty.
For \(L\ge4d^2\) use only \(h=\min(H,\floor{d^2/16})\) rows,
so \(h\ge H_0\). At \(N=hd\) we lose at most
\(h\log(2h)\le wd^2/4\). For \(L\le N\) this is below the gap
between \(3wd^2\) and \(2wd^2\) above. For \(L\ge N\),
\((N-4)/2-wd^2/4>2wd^2\) and \((N-4)/4>D\), so
\eqref{eq:padded-sphere} still suffices.

Conversely, for \(d_0=4^{\floor{\log_4 d}}\) the proof in
Section~\ref{sec:lower} at trace \(ms+d_0\) gives more distinct
Grams than the upper estimate \eqref{eq:signed} for \emph{all}
labelled arrays of height \(h_0=\floor{m/256}\) in dimension \(d_0\).
Append zero columns to each Gram realization to reach \(d\).
At height \(\floor{h_0d_0/d}\) the number of slots has not increased,
and padding slots by zeros embeds the new sphere into the old one.
Since \(d_0>d/4\), this proves the matching order for the labelled
comparison and hence for orbits. Both competitor counts are
nondecreasing in height by zero padding. This completes the proof
of Theorem~\ref{thm:ceilings}.

\subsection{Sparse rows shared between blocks}
In a block construction as in Appendix~\ref{sec:packing}, suppose
the rows for block \(i\) have first entries \(T_i\) in that block
and further entries \(A_i\) on \(n\) common columns. For a competing
factor with block columns \(X_i\) and common columns \(Y\) the
mixed equations include \(X_i\tp Y=T_i\tp A_i\). If \(X_i\) is
supported on \(S_i\), the right side lies row by row in the
integral span of \(Y_{S_i}\). Testing just these spans with some
support slack permits extensive sharing.

\begin{proposition}\label{prop:sharing}
Fix integers \(t\ge2\) and \(Q\ge8\). Take \(1\le b\le n\)
matrices \(A_i\in\Z^{r\times n}\), \(r\ge1\), with at most
\(k\) nonzeros per row, where \(1\le k=o(\log n)\). Put
\[
 E=\sum_i\norm{A_i}_F^2,\qquad
 L=16t^4 Q^{kt(t-1)}(k+1)\ceil{\log(2n)}=n^{o(1)} .
\]
For all sufficiently large \(n\) one can choose a single integral
matrix \(Y\) and row sets \(S_i\) with
\[
 \#\mathrm{rows}(Y)\le br/t+krL+n,\quad
 \norm Y_F^2\le E+n,\quad |S_i|\le r+4n/Q+k^2L ,
\]
such that each row of \(A_i\) belongs to the integral span of
\(Y_{S_i}\). With budget \(E\) one can cover all but at most
\(n\) individual input rows in total.
\end{proposition}

\begin{proof}
Choose \(M_i\subseteq\{1,\ldots,n\}\) with independent inclusion
probabilities \(1/Q\) across all blocks and coordinates. The
probability of some size exceeding \(4n/Q\) is at most
\(n2^{-2n/Q}\) by \(\mathbb E2^{|M_i|}\le2^{2n/Q}\).
We require also that for every list of \(L\) distinct block indices
\(i_a\) paired with disjoint nonempty sets \(P_a\) of size at most
\(k\), some \(t\) labels satisfy
\(P_c\subseteq M_{i_a}\) for all distinct \(a,c\) among them.

There are at most \(2^{(k+1)\ceil{\log(2n)}L}\) lists by padding
each sorted set with zeros. For a fixed list greedily choose
\(t\)-subsets of its labels meeting pairwise in at most one label.
Each choice deletes at most \(\binom t2\binom{L-2}{t-2}\)
possibilities, giving at least
\[
 \frac{\binom Lt}{\binom t2\binom{L-2}{t-2}}
      =\frac{\binom L2}{\binom t2^2}\ge L^2/t^4
\]
choices. Their events are independent. Each bit tested specifies
a block and a coordinate, determining the ordered pair of distinct
labels by disjointness. Success probability is at least
\(p=Q^{-kt(t-1)}\) for each choice. Thus failure for any list
costs at most \(2^{(k+1)\ceil{\log(2n)}L-pL^2/t^4}<1/2\).
Fix sets meeting both requirements.

Include all \(n\) coordinate units in \(Y\). Keep a common set
\(C\) of deleted coordinates, initially empty. In each pass work
outside \(C\), discarding zero restrictions. Repeatedly choose
\(t\) remaining rows from distinct blocks with disjoint nonempty
supports satisfying the inclusions above. Store their sum as one
row and remove them. Each participant recovers its restriction
by subtracting the other entries using units on \(M_i\).
Disjointness preserves total squared norm in this step.

When no such tuple remains, choose a maximal collection of remaining
rows in distinct blocks with disjoint nonempty supports. Its size
is less than \(L\) by the list property. Store separately all
remaining restrictions in its blocks, using at most \(rL\) rows,
and enlarge \(C\) by the union of its supports. Every other
nonzero restriction loses at least one coordinate by maximality.
Hence at most \(k\) passes suffice and \(|C|\le k^2L\).
Each block uses at most \(r\) associated stored rows and the units
on \(M_i\cup C\). Deleted entries can be restored by those units.
The grouped rows cost at most \(br/t\) positions, and only the
coordinate units increase the energy budget.

For budget \(E<n\) omit all nonzero rows and take \(Y\) empty.
For \(E\ge n\) replace nonzero rows by zeros until the removed
energy reaches \(n\), using at most \(n\) omissions, then apply
the construction to the remainder.
\end{proof}

For \(b\asymp n/\log n\) and \(r\asymp n\), the height bound is
\(br/t+o(br)\), with arbitrarily small fixed proportional support
slack by increasing \(Q\). At the exact budget the sum of the
dimensions lost modulo the selected spans is at most \(n=o(br)\),
even after left multiplication by the \(T_i\tp\). The relaxation
omits the self and mutual Gram equations for the \(X_i\), and
also \(Y\tp Y=\sum_i A_i\tp A_i\). For instance merging
\((1,0),(0,1)\) into \((1,1)\) preserves energy but changes the
mixed entry. The proposition gives no compression of the full Gram.

\clearpage
\appendix
\section{A second lower bound by sublattice packing}\label{sec:packing}

\begin{proposition}\label{prop:packing}
For \(E\ge1\) and every totally real order \(R\) of degree at most
\(E\),
\[
        c_E d^2/L_d^2\le g_R(d)\le W(Ed)
\]
with \(c_E>0\) independent of \(R\). For each \(R,d\) the lower
bound can be witnessed by an integral positive definite Gram
representable over \(\Z\). Moreover, for an absolute \(c>0\),
\[
        c(re)^2/L_{re}^2\le B(r,e)\le g_{\Z}(re).
\]
\end{proposition}

\begin{proof}
The upper bounds follow from \eqref{eq:bridge}.
We first construct many Grams and count their short factors
over \(\Z\) without using the clique argument.

\subsection*{A set of short vectors}
For \(u\ge1740\) put \(b=2^u\). There is a full sublattice
\(M\subset\Z^u\) with
\[
 \mu(M)\ge u/16,\qquad w_1,\ldots,w_b\in M
       \text{ distinct},\qquad \norm{w_j}^2\le9u .
\]
Take the kernel of a uniform random linear functional modulo \(b\).
It contains \(b\Z^u\). For fixed nonzero \(v\) with
\(\norm v^2<u/16\), condition on all coefficients except one
at a nonzero coordinate \(v_i\). The probability of zero is at most
\(\gcd(v_i,b)/b\le u/b\).
For \(a=\floor{u/16}\) there are at most
\(2^a\binom{u+a}a\le2^{u/2}\) candidates by the absolute-sum
bound. Indeed \(a\log(2\mathrm e(u+a)/a)\) is increasing for
\(a>0\) and \(34\mathrm e<128\). The union bound is less than
one. In the box \(\{0,1,2,3\}^u\) some fiber contains at least
\(4^u/b=b\) points. Subtract one common point to get the \(w_j\),
possibly including zero. Let \(D\) be a basis matrix of \(M\)
and \(v_j=D^{-1}w_j\in\Z^u\).

\subsection*{The cross terms}
Use \(b^2\) rows indexed by \((i,j)\in\{1,\ldots,b\}^2\).
The first \(bu\) columns consist of \(b\) blocks of width \(u\).
Row \((i,j)\) has \(v_j\tp\) in block \(i\) and is zero in the
other blocks. In each of \(bu\) further columns independently
choose one row \((i,j)\) for each \(i\) to receive a one, with
zeros elsewhere. Each such column has squared length \(b\).
Its inner products with the first blocks recover its \(b\) choices,
so there are \(b^{ub^2}\) distinct Grams.

Take \(K=2^{1740}\) and pad any short competitor to \(H=b^2/K\)
rows. In each row of the first part, transform each block by \(D\)
on column vectors. The resulting \(bH\) vectors \(x\in M\) satisfy
\begin{equation}\label{eq:letters}
                \sum\norm x^2=b\sum_j\norm{w_j}^2\le9ub^2
\end{equation}
by contracting each diagonal Gram block with \(D\tp D\).
Charge \(j_x=\ceil{16\norm x^2/u}\). A positive unrounded charge
is at least one, so the total charge is at most \(288b^2\).
Listing the positions with multiplicity in sorted order and padding
with a dummy gives at most
\((bH+1)^{288b^2}\le b^{4\cdot288b^2}\) patterns.
At charge \(j\), packing at separation \(\sqrt{u/16}\) gives at
most \((1+2\sqrt j)^u\le3^{ju}\le b^{2j}\) choices. Thus the
first part has at most \(2^{1728ub^2}\) possibilities.

A remaining column has absolute sum at most \(b\), giving at most
\(2^b\binom{H+b}b\le(12b/K)^b\) possibilities since \(H\ge b\).
The ratio of the number of short factors to the number of Grams
is at most \((12\cdot2^{1728}/K)^{ub^2}<1\).
For large \(d\) take the largest \(u\) with \(2u2^u\le d\).
Then \(d<4(u+1)b\) and \(u+1\le L_d\), giving the asserted lower
order. If the constructed Gram is singular, take a basis of the
integral column lattice, then pad by an orthogonal identity. Any
factor on the basis pulls back to the original columns. This also
works for competitors over an order.

\subsection*{Competitors over an order}
For an order \(R\) of degree \(e\), use the metric
\(\norm{x}_R^2=\operatorname{Tr}_{K/\Q}(x^2)/e\)
where \(K\) now denotes its field of fractions. Its squared minimum
is one, since for nonzero \(x\) the arithmetic-geometric mean gives
\(\norm{x}_R^2\ge|N_{K/\Q}(x)|^{2/e}\ge1\).
The tensor lattice \(M\otimes_{\Z}R\) has squared minimum at least
\(u/(16e)\). Indeed, by Smith reduction of the integral coefficient
matrix, every nonzero tensor is \(\sum_{i=1}^l a_i\otimes c_i\)
with both lists independent and \(l\le e\), absorbing each nonzero
diagonal multiplier in one factor. For their Gram matrices \(A,C\)
the squared length is
\[
 \tr(AC)=\tr(A^{1/2}CA^{1/2})
 \ge l(\det A\det C)^{1/l}\ge\mu(M)\mu(R)/l ,
\]
by \eqref{eq:cube} on the two generated sublattices.

Apply normalized field trace to \eqref{eq:letters} after the same
integral contraction. Charge each tensor position
\(\ceil{16e\norm x^2/u}\), for a total at most \(288eb^2\).
The packing dimension is \(eu\), so the first count becomes
\(2^{C_eub^2}\) with \(C_e=288e(4+2e)\). Take
\(K_e=2^{C_e+2e+4}\), \(u\ge\log_2 K_e\), \(H=b^2/K_e\).
In each remaining column the \emph{floors} of the individual
normalized squared norms sum to at most \(b\), with zero floor
forcing zero. For floor \(j\ge1\) there are at most
\((1+2\sqrt{j+1})^e\le4^{ej}\) choices, by packing and the
inequality at \(j=1\) followed by induction. The column count is
at most
\[
        \binom{H+b}b4^{eb}\le(6\cdot4^e b/K_e)^b .
\]
Thus the ratio is at most \((6/16)^{ub^2}<1\).
Passing to general \(d\) as before, reducing the constant for
finitely many small dimensions and taking a minimum over \(e\le E\),
proves uniformity. The witnessing Gram may depend on the order.
Packing also explains a limitation of this construction. A ball
whose radius is a fixed multiple of the minimum distance contains
at most exponentially many points in the dimension, so simply
enlarging the set of letters at this scale cannot remove the
logarithmic cost in its dimension.

\subsection*{Bilinear forms}
If either group has size one the integer result applies. Otherwise
split both index sets as evenly as possible. Use only products
\(X_iY_j\) in the first-first and second-second rectangles, each
of size at least \(re/9\). For large \(re\) take the largest \(u\)
with \(u2^u\le re/18\). In each rectangle the longer side has
length at least \(\sqrt{re}/3\ge2u\). Lay out disjoint runs of
\(u\) cells parallel to it, losing less than half the cells.
Use \(b\) such runs in the first rectangle for the first blocks
and \(bu\) cells in the second for the remaining columns.

The coefficient of \(X_i^2Y_j^2\) forces every unused position
to be zero in every competing decomposition. For distinct indices
in both groups, the coefficient of \(X_i X_k Y_j Y_l\) equals
\(2(G_{ij,kl}+G_{il,kj})\) for the Gram on product coordinates.
Across the two occupied rectangles the second term vanishes.
Within a run one index is fixed, so each off-diagonal coefficient
is twice a single entry. Thus all cross terms, the diagonal blocks
needed in \eqref{eq:letters}, and the remaining diagonal norms are
visible. The integer count applies without assuming recovery of
other entries. Since \(re<36(u+1)b\) and \(u+1\le L_{re}\), the asserted lower bound
follows, again adjusting the constant for small products.
\end{proof}

\section*{Formal verification}
The \texttt{lean/} distribution contains 43 Lean 4.34.1 source
files with Mathlib \texttt{v4.34.1}. It checks both bounds and
the limit in Theorem~\ref{thm:waring}, the strict lower bound
\eqref{eq:phi} for \(\phi(s)\) and Theorem~\ref{thm:embed} for
\eqref{eq:table}, including the original \(20d\) embedding at
quartic squared minimum and cubic multiplier. In particular,
\texttt{gZ\_bound} and \texttt{phi\_lower\_bound} give numerical
statements about least values. The four declarations checked against
the original locked propositions are
\begin{center}
\small\begin{tabular}{l}
\texttt{MordellWaring.mordell\_waring\_poly}\\
\texttt{MordellWaring.short\_dual\_primitive\_embedding}\\
\texttt{MordellWaring.large\_minimum\_and\_scaling\_embedding}\\
\texttt{MordellWaring.order\_pythagoras\_poly}
\end{tabular}
\end{center}
The last declaration covers matrices and scalar squares.
In \texttt{Projection.lean}, \texttt{compress\_\allowbreak rank} gives
\(W(\rank(A\tp A))\) with real Gram rank. This equals
\(W(\rank A)\) since \(\ker(A\tp A)=\ker A\) over \(\R\).
The result \texttt{scaling\_\allowbreak primitive\_\allowbreak image} there proves
primitivity of the scaled image even for singular inputs.
For right modules, \texttt{order\_\allowbreak rational\_\allowbreak pairings} in
\texttt{RationalModules.lean} gives the bound \(W(ed)\), while
\texttt{order\_\allowbreak generated\_\allowbreak pairings} in \texttt{OrderForms.lean}
gives forms in the input span with bound \(W(n)\).
The latter forms also meet the first bound by \(n\le ed\)
as in Section~\ref{sec:orders} and monotonicity of \(W\).
The SHA-256 digest of \texttt{Spec.lean} recorded in
\texttt{lean/SPEC.lock} is
\begin{center}
\small\texttt{037f4ca23b71d54d773c02d66b0fa5d8afb93a2e072d83bdf77b37d85ae9581f}
\end{center}

\texttt{EXPONENT\_SPEC.lock} records the SHA-256 digest of
\texttt{ExponentSpec.lean}. The six theorems added in version 2 belong
to the same namespace. Theorems \texttt{signed\_count}
and \texttt{pair\_recovery} give \eqref{eq:signed} and
Lemma~\ref{lem:recover}. For \(d=4^t\), \texttt{power\_obstruction}
gives the positive definite example with a binary factor containing
an identity block. Orthogonal padding gives \texttt{gram\_lower\_bound}
in every dimension \(d\ge4^{1024}\). Theorems \texttt{gZ\_lower\_bound}
and \texttt{growth\_exponent} give \eqref{eq:growth} and the limit.

The Lean sources contain no \texttt{sorry}. The axiom reports for
all ten declarations list only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. Both kernel replays passed, including the
fresh replay of the imported environment.
The proofs are noncomputable. The Lean development is unchanged
from \cite{ChenTwo}. In particular the block shear, the small-rank
bounds in Theorem~\ref{thm:small} and the method limits in
Theorem~\ref{thm:ceilings} lie outside its scope.
Appendix~\ref{sec:packing},
Theorem~\ref{thm:extreme}, the shorter pivot and thresholds
\eqref{eq:short} and \eqref{eq:twenty}, and the obstructions of
Section~\ref{sec:limits} lie outside the Lean certificate. The same
applies to the bit bound in Section~\ref{sec:bits}, numerical
examples, integral lifts and higher powers.

\subsection*{Code availability}
The companion file \texttt{verify\_certificates.py} uses the Python
standard library and exact integer, rational and modular arithmetic.
It checks finite cases of the signed count, the lattice construction
and specialization. Independent Jacobi-sum calculations test
\eqref{eq:gauss} in degrees \(4,6,8,9,12\), including inverse
indices distinguishable in degree nine. Further tests check the
frequency separation, both pivot constructions, the volume and
packing estimates, Examples~\ref{ex:far}, \ref{ex:ideal} and
\ref{ex:six}, singular pullbacks, successive rank drops and integral
trace lifts. The program enumerates all decompositions for \(127\)
quartic and \(31\) sextic subsets of unit powers. These finite
checks supplement the proofs for unbounded parameters.

For Theorem~\ref{thm:small} the program constructs the binary
catalogue and checks the two rounds of reflections. It compiles
\texttt{ternary\_certificate.cpp} with \texttt{g++} in C++17 mode,
runs it once per remaining class and checks every traversal count.
It verifies the span and fifth-position conditions, the fourteen-row
control and the numerical cases in the projection proof.
Other tests cover the shear identity, the Schur complement, dyadic
charges, trace counts, disjoint orbit collisions and sparse sharing.
The genus theorems are invoked from the literature. The induction
over arbitrary powers of three and the asymptotic estimates are
proved in the text.

\subsection*{Use of generative AI}
The author used generative AI tools for mathematical exploration,
proof checking and manuscript editing, and in preparing the
verification code and the Lean formalization. The author is
responsible for all arguments, computations and text in this paper.

\end{document}